\documentclass[10pt,reqno]{amsart}
\usepackage{amssymb,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={When unit vectors force integer flows},
  pdfauthor={Amir Jafari},
  pdfsubject={Graph theory and combinatorics},
  pdfkeywords={unit-vector flows, balance rank, nowhere-zero flows,
    circular flows, cubic graphs, cycle double covers, cyclic covers}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\nz}[1]{\mathrm{NZ}_{#1}}
\newcommand{\AW}{\mathrm{AW}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\title{When unit vectors force integer flows}
\author{Amir Jafari}
\address{New Uzbekistan University, Tashkent, Uzbekistan}
\email{\href{mailto:a.jafari@newuu.uz}{a.jafari@newuu.uz}}

\begin{document}

\begin{abstract}
The balance rank of a unit-vector flow counts the independent equations that the vertices impose on its directions. We prove that rank at most three forces a nowhere-zero \(4\)-flow in every real normed space. Rank four suffices in Euclidean space. For cubic graphs the sharp bounds are four in general and five under strict convexity. A cubic graph with an oriented five-member cycle double cover and no nowhere-zero \(4\)-flow has minimum rank six in every strictly convex space of dimension at least four.

The circular flow number alone gives little control over rank. For each integer \(n\ge2\) we exhibit three simple, planar, \(3\)-edge-connected graphs with circular flow number \(3+1/n\) and minimum Euclidean plane ranks \(3\), \(4\) and \(\infty\), where \(\infty\) means no unit flow exists. For alternating double wheels we compute the circular flow number and determine the least odd degree greater than one of a cyclic cover admitting a \(3\)-flow, if such a cover exists. On wheels with \(2n\) rim edges and \(3\nmid n\), the excess of the flow index over two is of order \(n^{-2}\) in every smooth strictly convex plane.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Suppose three unit vectors sum to zero at a vertex. Can we replace them
by nonzero integers and still have a flow? At a single vertex the answer
is easy. Point all three arrows outwards and assign the values \(1,1,-2\).
The difficulty begins at the other ends of the edges, where the same
choices must work again.

Consider a \emph{unit-vector flow} on a graph \(G\). Each oriented edge
carries a vector of norm one, and at each vertex the incoming and outgoing
sums agree. We may reverse an edge if we also negate its value.
In the Euclidean plane, three outward unit vectors can sum to zero only
if they make angles of \(120^\circ\). Once one is known, the other two
are determined as an unordered pair. On a connected cubic graph this
determines all three directions up to sign. Orient the edges so that
their values belong to a fixed triple \(u,v,w\) with \(u+v+w=0\).
Every vertex is now a source or a sink, so the graph is bipartite. The substitution
\[
                       u\longmapsto 1,\qquad
                       v\longmapsto 1,\qquad
                       w\longmapsto -2
\]
works simultaneously at every vertex. We have obtained a nowhere-zero
\(3\)-flow.

In three dimensions a triple can rotate about a shared edge. The
Petersen graph admits a Euclidean unit-vector flow in three dimensions
\cite[Proposition~2.3]{Fu}, yet has no nowhere-zero \(4\)-flow. How
many independent balance equations must a unit flow impose before
this can happen?

\subsection{Balance rank}
Fix a unit flow \(f\) in a real normed space \(X\). Choose one
representative \(u_i\) from each antipodal pair of values used, and
reorient the edges so that every edge in class \(E_i\) carries \(u_i\).
Following Fu, Luo, Tian and Ye \cite[Definition~3.1]{Fu}, put
\begin{equation}\label{eq:H}
 h_i(v)=d^+_{E_i}(v)-d^-_{E_i}(v),\qquad
 H=(h_i(v))_{i,v},\qquad r(f)=\rk_{\R} H .
\end{equation}
We call \(r(f)\) the \emph{balance rank}. Changing a representative
negates a row and leaves the rank unchanged. The column at \(v\)
records the equation \(\sum_i h_i(v)u_i=0\). In the opening example
each column is \(\pm(1,1,1)^{\mathsf T}\). The vectors span a plane, but
there is just one independent equation.

Here is one reason to count these equations. Replacing every \(u_i\)
by an integer \(t_i\) works precisely when \(H^{\mathsf T}t=0\). If
\(1\le |t_i|\le j-1\) for every \(i\), the result is a nowhere-zero
integer \(j\)-flow. There is also a second way to use a small rank.
We can split a class into parts and reorient them separately. This
lets us find an integer flow even when we have no single substitution
for the given directions.

Write \(\rho_X(G)\) for the minimum balance rank of a unit flow in \(X\),
with value \(\infty\) if none exists. We abbreviate the existence of
a nowhere-zero integer \(j\)-flow by \(\nz{j}\). A \emph{square section}
is a two-dimensional linear subspace of \(X\) isometric to
\(\ell_\infty^2\). The norm is \emph{strictly convex} if the unit sphere
contains no nontrivial line segment.

\subsection{When low rank forces an integer flow}
For \(\dim X\ge3\), Theorems~\ref{thm:one}, \ref{thm:two}
and~\ref{thm:threegen} give the following classification.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & \multicolumn{2}{c}{\(\rho_X(G)\)}\\
\cmidrule(l){2-3}
Graph & No square section & Square section\\
\midrule
All degrees even & \(0\) & \(0\)\\
Some odd degree, with \(\nz{3}\) & \(1\) & \(1\)\\
\(\nz{4}\) without \(\nz{3}\) & \(3\) & \(2\)\\
Without \(\nz{4}\) & \(\ge 4\) & \(\ge 4\)\\
\bottomrule
\end{tabular}
\end{center}

The third row is where the geometry of the unit ball first matters.
A square allows the two coordinates of a flow over \(\F_2^2\) to be
realized with only two independent balance equations. Conversely,
when \(\nz{3}\) fails, two independent equations force a square.
This converse holds already in dimension two.

How far can we raise the lower bound in the last row? In every norm, rank at most
three forces \(\nz{4}\). The proof in Section~\ref{sec:threegeneral}
uses parity to confine an odd cut to a few edge classes. Averaging two
classes then yields a second restriction on the same directions.
In Euclidean space rank four suffices, in any dimension
(Theorem~\ref{thm:four}). We give the longer proof in
Appendix~\ref{sec:four}. In particular \(r=4\) suffices for the plane
in the problem of Wang, Cheng, Luo and Zhang \cite[Problem~2.2]{W}.

For cubic graphs each column has exactly three nonzero entries.
Their incidence structure raises the sufficient rank to four for
arbitrary norms and to five under strict convexity
(Theorem~\ref{thm:cubic}). Both bounds are sharp. For example, the
Petersen graph has minimum rank five in \(\ell_1^3\) and \(\ell_\infty^3\),
and six in every strictly convex space of dimension at least four.
Theorem~\ref{thm:fivecover} gives the same equalities for any cubic
graph with an oriented five-member cycle double cover and no \(\nz{4}\).

\subsection{Keeping the circular flow number fixed}
A scalar flow gives another measure of how closely a graph approaches
a \(3\)-flow. Its circular flow number \(\phi_c(G)\) is the least
\(q\ge2\) for which some orientation supports a real flow with all
values in \([1,q-1]\), or \(\infty\) if no such flow exists.
How much can we infer from this one number about a unit flow in the plane?

For every integer \(n\ge2\), we start with a planar graph of Miraftab
and Ulyanov \cite[Corollary~3.6]{MU} with \(\phi_c=3+1/n\) and no unit
flow in any strictly convex plane. Contracting two cycles makes a
Euclidean plane unit flow possible, with minimum rank three. Replacing
one edge forces a fourth independent equation. Throughout these changes
the circular flow number stays fixed, and the graphs remain simple,
planar and \(3\)-edge-connected (Theorem~\ref{thm:three}).

The calculation rests on a matching formula for graphs with two
distinguished vertices (Theorem~\ref{thm:hub}). Applied to alternating
double wheels, it gives the exact circular flow number. On a wheel with
\(2n\) rim edges and \(3\nmid n\), the excess over three is of order
\(1/n\). If instead we allow vectors in a smooth strictly convex plane
and ask how much their lengths must vary, the answer is of order
\(1/n^2\) (Theorem~\ref{thm:near}). Section~\ref{sec:covers} studies
a third possibility, keeping the integer values but passing to a
cyclic cover. We determine the least odd degree greater than one
that permits a \(3\)-flow on each wheel, whenever such a degree exists.

\subsection{Relation to earlier work}
Thomassen \cite{Th} studied flows with prescribed values, including roots
of unity and the six directions of a regular tetrahedron. Wang et al.~\cite{W} developed the rank approach in the Euclidean plane, and
Houdrouge, Miraftab and Morin \cite{H} carried it to the sphere.
Fu et al.~\cite[Theorems~1.4 and~3.3]{Fu} proved that rank at most
two forces a \(4\)-flow for every \(\ell_p\) norm and characterized
\(3\)-flows by rank at most one in \(\ell_p\) planes. Our square-section
criterion extends \cite[Theorem~1.10]{W}. The rank-three theorem
also removes the restriction on the norm.

Li, Li, Luo and Su \cite[Corollary~1.12]{Li} construct unit flows
from \(3\)- and \(4\)-flows for \(\ell_p\) norms. Miraftab and Ulyanov
\cite[Proposition~3.1 and Corollary~4.4]{MU} treat arbitrary norms.
They classify plane unit flows on cubic graphs and, under strict
convexity, on graphs of maximum degree four
\cite[Theorems~3.2 and~3.5]{MU}. Their Theorem~4.3 determines the
minimum size of a universal antipodal set for graphs with a \(4\)-flow.
We bound the rank of the equations on these values in
Section~\ref{sec:cdc} and use their five-point construction on the
Petersen graph in Section~\ref{sec:cubic-sharp}. We cite version~1
of \cite{MU} throughout.

\section{A single relation and a circular flow}\label{sec:palette}

Graphs are finite and may have parallel edges. All normed spaces are real. Loops can be deleted and restored with any allowed value. An odd cut is a cut with an odd number of edges. For an orientation, the divergence of an edge weighting is the outgoing sum minus the incoming sum. A flow has divergence zero. An integer \(j\)-flow here has nonzero absolute values at most \(j-1\). A circular \(q\)-flow has real values in \([1,q-1]\) in some orientation. The least such \(q\ge2\) is \(\phi_c(G)\), with value \(\infty\) if there is no such flow. A modulo-\(l\) orientation has divergence divisible by \(l\) when every edge carries one.

By Tutte's flow theorem \cite{Tutte}, existence of a nowhere-zero flow over a finite abelian group of order \(j\) is equivalent to \(\nz{j}\). In particular \(\nz{3}\) is equivalent to a modulo-three orientation. Taking the group \(\F_2^2\) identifies \(\nz{4}\) with a cover of the edges by two even subgraphs, one for each coordinate. An even subgraph has even degree at every vertex. We allow isolated vertices in it.

\begin{lemma}[Equal parts]\label{lem:parts}
If an oriented edge set has divergence \(l z\) with \(l\) a positive integer and \(z\) integral, it partitions into \(l\) parts each of divergence \(z\).
\end{lemma}
\begin{proof}
Give every edge value \(1/l\). While any values are fractional, the fractional edges have no vertex of degree one, since the prescribed divergence is integral. Push flow around an undirected cycle of fractional edges, using signs from a traversal, until one value reaches zero or one. This preserves the divergence and the unit box. The edges of final value one give the first part. Remove it and repeat. The same argument rounds any feasible flow with integral bounds and prescribed integral divergence.
\end{proof}

Thomassen \cite[Theorem 9 and the paragraph following it]{Th} observes that an odd cut must see every value of a minimally dependent set over the rationals. The following statement gives an exact graph criterion. We allow any finite nonempty set \(U=\{u_1,\ldots,u_m\}\) of nonzero vectors, with signs absorbed by orientation. A flow with values in \(U\) may leave some values unused. In \eqref{eq:H} we group values only up to sign, even when distinct values lie on the same line. Define
\[
 L(U)=\min\left\{\sum_i|a_i|:\ a\in\Z^m,\quad
       \sum_i a_i u_i=0,\quad\sum_i|a_i|\text{ odd}\right\},
\]
with minimum \(\infty\) for the empty set. Opposite values can be identified at the outset since doing so preserves the minimum odd length.
The equivalence of the last two conditions below is due to Jaeger
(see \cite[Proposition~4.4]{LT}). We include the short rounding argument
because it also gives the rank constraint in the first condition.
\begin{theorem}[One relation]\label{thm:one}
If \(L(U)=2k+1<\infty\), the following are equivalent.
\begin{enumerate}
\item \(G\) admits a flow with values in \(U\) of balance rank at most one.
\item \(G\) has a modulo-\((2k+1)\) orientation.
\item \(\phi_c(G)\le 2+1/k\).
\end{enumerate}
If \(L(U)=\infty\), even graphs are exactly the graphs admitting a flow with values in \(U\). When the space of rational relations on \(U\) has dimension at most one, the rank condition in the first assertion is automatic.
\end{theorem}
\begin{proof}
An odd-degree vertex gives a relation of odd length, by reducing its column modulo two and summing coordinates. Thus the infinite case follows by orienting even graphs along Euler tours.

Suppose the rank is one. The integer points on the column line are the multiples of one primitive vector \(a\). Write \(h_i=a_i z\) for an integral row \(z\). Reversing classes of negative coefficient gives divergence \(l z\), where \(l=\sum_i |a_i|\). If the graph has an odd degree then \(l\) is odd and \(l\ge 2k+1\). By Lemma~\ref{lem:parts}, reversing \((l-2k-1)/2\) equal parts gives the desired orientation. Even graphs, including all rank-zero cases, admit it directly.

Conversely split a modulo-\((2k+1)\) orientation into \(2k+1\) equal-divergence parts. Assign these parts the terms of a shortest odd relation, with signs, one term per part. The resulting flow has all rows proportional. To obtain a scalar flow from the same partition, assign \(k\) to \(k+1\) parts and \(-(k+1)\) to the other \(k\). Reverse the negative edges and divide by \(k\). In reverse, scale a circular flow by \(k\), round within \([k,k+1]\) as in Lemma~\ref{lem:parts}, and reverse the edges of value \(k+1\). All signed values are now \(k\) modulo \(2k+1\), a unit modulo that number.

Finally each column is itself a rational relation. This proves the last assertion.
\end{proof}

\begin{example}[Three ways to see the same threshold]\label{ex:th}
The two real sets used by Thomassen \cite[Theorems~8 and~9]{Th} have an exact threshold. For \(k\ge1\) and irrational \(\alpha\), each of the sets
\[
 \{1,1+1/k\},\qquad \{1,\alpha,\alpha+1/k\}
\]
admits a flow on exactly the graphs with \(\phi_c\le 2+1/k\). The primitive relations have coefficients \((k+1,-k)\) and \((1,k,-k)\), respectively. When \(2k+1\) is prime its complex roots of unity give a third such set, by the prime cyclotomic polynomial. For \(k=2\), asking for fifth-root flows at edge-connectivity nine is therefore equivalent to asking for circular \(5/2\)-flows there. This concerns zero boundary. As an immediate consequence of \cite[Theorem 1.12]{LT}, connectivity \(12\) suffices for a fifth-root flow, compared with \(14\) in \cite[Theorem 5]{Th}.
\end{example}

The odd-cut observation has a quantitative form. For a primitive relation \(a\) generating all the relations, the signed count vector across an odd cut equals an \emph{odd} multiple of \(a\). Hence at least \(|a_i|\) edges of value \(u_i\) cross it for each \(i\). If its size is \(L(U)\), all these bounds are equalities and each class crosses coherently in its chosen orientation.

In any normed plane each unit vector extends to a triple of unit vectors summing to zero, as in \cite[Proposition~3.1]{MU}. Fix a unit vector \(x\) and move \(y\) continuously along the unit circle from \(x\) to \(-x\) until \(\|x+y\|=1\). Applying Theorem~\ref{thm:one} to this triple, and in the other direction to the values of any rank-one unit flow, proves that \(\rho_X(G)\le1\) is equivalent to \(\nz{3}\) whenever \(\dim X\ge2\). Indeed, a shortest odd relation on unit vectors has length at least three.

\section{Rank two and the shape of the ball}\label{sec:two}

\begin{theorem}\label{thm:two}
Let \(X\) have dimension at least two. If \(X\) has no square section, then \(\rho_X(G)\le2\) is equivalent to \(\nz{3}\). If \(X\) has a square section, then \(\rho_X(G)\le2\) is equivalent to \(\nz{4}\).
\end{theorem}

Why should a square enter a question about flows? Suppose \(x,y\) are independent and
\[
                  \|x\|=\|y\|=\|x+y\|=\|x-y\|=1 .
\]
Convexity puts the square with vertices \(\pm x\pm y\) inside the unit ball. A norming functional at \(x\) vanishes on \(y\), by evaluating it at \(x+y\) and \(x-y\). The symmetric assertion holds at \(y\). These two functionals put the plane section inside the same square.

Conversely a square lets us superimpose two even subgraphs covering the edges. Orient each along Euler tours and use its signed indicator as one coordinate. All values lie, up to sign, among the four directions \(x,y,x+y,x-y\) of that square. Their relation space has dimension two, giving the required rank. This is the square case of the construction in \cite[Theorem~4.3]{MU}. The rank-three theorem below will show that every rank-two unit flow gives \(\nz{4}\), regardless of the norm. In view of Section~\ref{sec:palette}, the only implication still to prove here is that a graph without \(\nz{3}\) can support rank two only if the norm contains a square.

\subsection{Two columns suffice}

Take a component without a \(3\)-flow. Its rank is still at most two and must be exactly two. A unit flow rules out bridges. The odd-cut theorem of Lov\'asz, Thomassen, Wu and Zhang \cite[Corollary 4.15]{LT} gives an odd cut of size three or five. Add the columns of \(H\) over one shore and reverse whole classes so the resulting vector \(\eta\) is nonnegative. Its coordinate sum is odd and at most five. Since \(\sum_i\eta_i u_i=0\), no coordinate exceeds half that sum. Up to zeros and order, the possibilities are
\begin{equation}\label{eq:short}
             (1,1,1),\quad(1,2,2),\quad(1,2,1,1),\quad(1,1,1,1,1).
\end{equation}

Arrange that \(\eta_1=1\). In the column plane the vectors with first coordinate zero form a rational line. Let \(\psi\) be a primitive integral generator. Subtracting the first coordinate times \(\eta\) from any column leaves an integer multiple of \(\psi\). We have obtained
\begin{equation}\label{eq:tworows}
 h_i=\eta_i z+\psi_i w,\qquad z,w\in\Z^{V(G)},\qquad
                 \sum_i\psi_i u_i=0 .
\end{equation}
Every nonzero vector of the column plane has at least three nonzero coordinates, since two distinct labels are independent.

We shall try to reorient the graph so that the total divergence vanishes modulo three. Once the \(z\)-coefficient vanishes, only a multiple of \(w\) remains. A set with divergence \(l w\), \(l\ge2\), can supply \emph{any} such multiple modulo three. Indeed, split it by Lemma~\ref{lem:parts} and reverse zero, one or two parts. The three coefficients \(l,l-2,l-4\) are distinct modulo three.

Let \(I=\supp\eta\) and \(b_0=\sum_{i\notin I}|\psi_i|\). The classes outside \(I\) can be oriented to give \(b_0 w\). On \(I\), leave all signs positive when the sum in \eqref{eq:short} is three, and reverse class 1 when it is five. This cancels \(z\) modulo three. Hence \(b_0\le1\), or the preceding splitting argument would finish the orientation.

\subsection{What survives the sign choices}

\step{Four or five entries.}
Here \(\sum_i\eta_i=5\). For any \(j\in I\) with \(\eta_j=1\) we must have \(|\psi_j|\le1\). Indeed, after reversing class 1, its union with class \(j\ne1\) has divergence \(\psi_j w\), leaving \(z\)-coefficient three elsewhere. A larger absolute value would again permit splitting.

Reversing any one class of unit coefficient in \(\eta\) leaves \(z\)-coefficient three and changes the \(w\)-coefficient by \(\psi_j\) modulo three. If \(b_0=1\), at least one such \(\psi_j\) is nonzero by the support bound on \(\psi\). Reverse either that class or class 1 so the coefficient on \(I\) is nonzero modulo three. The outside sign cancels it. If \(b_0=0\) and both signs occur at unit entries, we can choose the change from \(0,1,-1\) and cancel directly. In the remaining case negate \(\psi\) if necessary so all its nonzero entries at unit positions are \(+1\). Then \(\eta-\psi\) loses at least two entries out of four or three out of five. Its first coordinate is one, contradicting the support bound.

\step{Three entries.}
Now \(\eta=(1,t,t)\), \(t=1\) or \(2\). Since \(\psi_1=0\) we need \(b_0=1\). Omitting zero rows, normalize
\[
         \psi=(0,a,b,1),\qquad |a|\ge|b|\ge1 .
\]
With the initial sign choice the fourth class cancels the remaining coefficient unless \(a+b\equiv0\pmod3\). Assume that congruence. We may arrange \(a>0\) by changing the sign of \(\psi\) and the fourth representative together.

If \(b<0\), the two vector relations give
\[
  (a+|b|)u_2=|b|(u_2+u_3)-u_4,\qquad
  a+|b|\le |b|/t+1 .
\]
It follows that \(a=|b|=t=1\). Taking \(x=u_2,y=u_3\) produces the square.

If \(b>0\), then \(a\le b+1\) by the triangle inequality. Equality of \(a,b\) would make \(u_4\) parallel to \(u_1\). Thus \(a=b+1\), and the congruence makes both nonzero modulo three. When \(t=2\), the even one of \(a,b\) gives a class with even divergence, which can be reoriented to zero by splitting it in half. Class 1 and the other class together give \(3z\) plus a nonzero multiple of \(w\) modulo three, canceled by class 4. When \(t=1\), the identity \(u_4=b u_1-u_2\) gives \(b\le2\), hence \(b=1\) by the congruence. Now \(x=u_1,y=u_2\) produce the square. This completes the needed implication.\qed

\section{An odd cut and three independent rows}\label{sec:threegeneral}

\begin{theorem}\label{thm:threegen}
In every real normed space a unit-vector flow of balance rank at most three implies a nowhere-zero \(4\)-flow. For \(\dim X\ge3\) the converse holds.
\end{theorem}

We seek two even subgraphs covering all edges. If this fails, each attempt to construct the first subgraph confines an odd cut to the remaining edges. At rank three the restrictions imposed by these cuts are incompatible.

\begin{lemma}[Parity test]\label{lem:parity}
Suppose \(G\) has no nowhere-zero \(4\)-flow. If \(F\subseteq E(G)\) has even complement, then \(F\) contains all edges of an odd cut.
\end{lemma}
\begin{proof}
Put \(J=E(G)\setminus F\). If every component of the spanning subgraph \(J\) has even cut, then each contains an even number of vertices of odd \(F\)-degree. Pair those vertices within each component and take the symmetric difference of paths in \(J\) joining the pairs. Adding this edge set to \(F\) gives a second even subgraph. Together with \(J\) it covers every edge, a contradiction.
\end{proof}

\begin{lemma}\label{lem:small}
Every bridgeless graph without a nowhere-zero \(4\)-flow has a cut of size three.
\end{lemma}
\begin{proof}
Work componentwise. A \(4\)-edge-connected component has two edge-disjoint spanning trees by the spanning-tree packing theorem \cite{NW}. For each tree extend its complement to an even subgraph by pairing odd vertices along the tree. The two extensions cover all edges.

If there is no cut of size three, it therefore remains to split at a two-edge cut. On each shore join its two exposed ends by a new edge, possibly a loop. Every cut in a smaller graph lifts with its size unchanged, by placing the opposite shore on the side of one exposed end. The smaller graphs are bridgeless and have no cut of size three. By induction on the order they have nowhere-zero \(\F_2^2\)-flows, the one-vertex case being immediate. Match the two new edge values by a linear automorphism of \(\F_2^2\) and give both original cut edges that value.
\end{proof}

\subsection{Forcing five labels}

Suppose the forward implication of Theorem~\ref{thm:threegen} fails. A class with zero row is already even, so always leave it in the complement. Split every other class \(E_i\) into \(g_i=\gcd_v|h_i(v)|\) parts of primitive divergence \(h_i/g_i\), using Lemma~\ref{lem:parts}. We call each part a \emph{layer}. Its \emph{residue} is its divergence row reduced modulo two. The primitive rows are rescalings of the original nonzero rows, possibly repeated. Their residues are nonzero and have binary rank at most three, since any minor nonzero modulo two is nonzero over \(\R\). Their sum \(s\), with multiplicities, is the degree parity vector.

A selection of layers whose residues sum to \(s\) has even complement. Lemma~\ref{lem:parity} puts an entire odd cut in the selection. Sum the original conservation equations over one shore. No unselected layer meets the cut, so every unselected row has sum zero on that shore. The selected cut sums give a relation on their unit labels, and their sum is odd. In particular, \(s\) cannot be the sum of at most two residues, since distinct unit directions are independent. For this argument a shortest representation uses distinct residues, hence distinct labels.

It follows that the binary rank is three, and in a basis \(A,B,C\) of residues we have \(s=A+B+C\). Any additional residue would express \(s\) using at most two. Thus only \(A,B,C\) occur and each has odd multiplicity.

Select one layer of each type. In the resulting cut relation every coefficient is nonzero, by pairwise independence. An unselected copy of a selected divergence would have the same nonzero cut sum, which is impossible. Since the choice was arbitrary, every \(g_i\) equals one.

Let \(N\) count the nonzero rows. Fix an initial selection and change one choice at a time to each of the remaining \(N-3\) labels. The resulting \(1+(N-3)\) cut columns are independent over \(\R\). Indeed each new label occurs with nonzero coefficient only in its own new column. Thus \(N\le5\). Conversely the column space has dimension three and lies in the relation space of the active labels, of dimension at most \(N-2\). Hence \(N=5\), and after reordering the residues are
\[
                         A,\ A,\ A,\ B,\ C .
\]

\subsection{Averaging until the first difference appears}

A three-edge cut exists by Lemma~\ref{lem:small}. All three labels are distinct up to sign, since two parallel unit vectors add to a vector of norm zero or two. A zero row crosses evenly, and the first three rows cross with the same parity. Thus the cut uses precisely the first three labels. Normalize signs so their cut sums are one. Then
\[
                         u_1+u_2+u_3=0 .
\]
Let \(t\ge1\) be largest such that \(h_1,h_2,h_3\) agree modulo \(2^t\). If they were identical then conservation would give \(h_4=h_5=0\). Put
\[
                 w_{ij}=(h_i-h_j)/2^t\bmod 2 .
\]
Appending the integral divided difference does not increase the real rank. Hence \(w_{ij}\) lies in the binary span of \(A,B,C\). Evaluating on the fixed cut removes the \(A\)-coefficient.

Choose a nonzero \(w=w_{ij}\) and let \(k\) be the remaining index. Repartition \(E_i\cup E_j\) into two sets of divergence \(d=(h_i+h_j)/2\) and put \(e=h_k\). We now have three disjoint sets with divergences \(d,d,e\). Repeat the following operation \(t-1\) times, each time splitting the union of one copy of \(d\) and the set with divergence \(e\).
\[
                  (d,d,e)\longmapsto
                  \big((d+e)/2,(d+e)/2,d\big).
\]
Initially \(d-e\equiv2^{t-1}w\pmod{2^t}\). Each step changes this difference to \(-(d-e)/2\), so every division is integral. At the end the difference has residue \(w\). Since the sum of the three rows has residue \(A\), the singleton has residue \(A\) and each duplicate has residue \(A+w\). This includes \(t=1\), when the first split already does the job.

The new sets may mix labels, but we need only their divergences. Select one duplicate and just enough of classes 4 and 5 to reach \(s\). In the odd cut supplied by Lemma~\ref{lem:parity}, the unselected duplicate and singleton both have zero cut sum. The map \((d,e)\mapsto((d+e)/2,d)\) is invertible. Working backwards gives
\[
               h_i(X)+h_j(X)=h_k(X)=0 ,
\]
where \(h(X)\) denotes the sum of row \(h\) on the witness shore \(X\).

If \(w=B+C\), the selected duplicate alone contains the odd cut, yet has cut sum zero. Otherwise the additional label is \(u_5\) for \(w=B\) and \(u_4\) for \(w=C\). Its cut count is odd. The original vector equation forces that label to be parallel to \(u_i-u_j\). Finally \(w_{12}+w_{23}+w_{31}=0\), and at least one term is nonzero. With only \(0,B,C\) available, two terms have the same nonzero value. Two sides of the nondegenerate triangle \(u_1,u_2,u_3\) would be parallel. This proves the forward implication.

\subsection{The rank of a cycle double cover}\label{sec:cdc}

The converse rests on a familiar construction. We give the rank calculation once,
since it also explains the sharp examples in the next section.

An \emph{oriented \(k\)-cycle double cover} consists of \(k\) indexed even
subgraphs, each oriented with zero divergence, such that each edge occurs in
two members with opposite orientations. Members may be disconnected or empty.
Let \(J\) be the simple graph on the \(k\) indices in which \(ij\) is an
edge when members \(i,j\) share an edge of \(G\). Assign points \(p_i\)
to the members. Relative to a fixed orientation of \(G\), give an edge
the value \(p_i-p_j\) if member \(i\) follows it and \(j\) opposes it.
This is the point assignment of Mattiolo et al.~\cite[Theorem~2.2]{MMRT},
also used in \cite[Theorem~4.1]{Li} and \cite[Section~4.1, (3)]{MU}.

\begin{lemma}\label{lem:coverrank}
Suppose \(\|p_i-p_j\|=1\) for \(ij\in E(J)\). The resulting unit flow has
balance rank at most
\[
                     |E(J)|-k+c(J)\le\binom{k-1}{2},
\]
where \(c(J)\) counts components, including isolated vertices.
\end{lemma}
\begin{proof}
First put \(e_i\) in place of \(p_i\), with \(e_i\) the \(i\)-th coordinate
vector of \(\R^k\). Each coordinate is a signed indicator of an oriented
member, hence a flow. There is one formal direction per edge of \(J\).
Its vector \(e_i-e_j\) is an incidence column of \(J\). The balance
columns therefore lie in the real cycle space of \(J\), of dimension
\(|E(J)|-k+c(J)\). This is at most the dimension for \(K_k\).

The linear map sending \(e_i\) to \(p_i\) preserves conservation. If
directions coincide up to sign, the corresponding rows of the balance
matrix are added with the appropriate signs. This cannot increase rank.
\end{proof}

To finish Theorem~\ref{thm:threegen}, a graph with \(\nz{4}\) has an
oriented four-member cover (see Luo, Zang and Zhang \cite[Lemma~3.6]{LZZ}).
Petty's theorem \cite[Theorem~4]{Petty} gives four equidistant points
in a three-dimensional subspace, scaled to mutual distance one. These
are the inputs in Miraftab and Ulyanov \cite[Lemmas~4.1--4.2, Theorem~4.3
and Corollary~4.4]{MU}. Lemma~\ref{lem:coverrank} bounds the rank of
their flow by \(\binom32=3\).\qed

\section{Sharp rank bounds for cubic graphs}\label{sec:cubic}

At a cubic vertex the balance equation has just three terms. This permits
two different ways of producing a scalar flow. We first try to colour
the directions by the three nonzero elements of $\F_2^2$. When this fails
at small rank, the obstruction contains a Fano plane. Its signed equations
then give an integer flow directly.

\begin{theorem}\label{thm:cubic}
Let $f$ be a unit-vector flow on a cubic graph $G$ in a real normed space.
Then $G$ has a nowhere-zero $4$-flow if either
\begin{enumerate}
\item $r(f)\le 4$, or
\item $r(f)\le 5$ and the norm is strictly convex.
\end{enumerate}
The Petersen graph shows that neither bound can be raised by one.
For $\ell_p$ spaces of unrestricted dimension the sharp
bound is $4$ for $p=1,\infty$ and $5$ for each $1<p<\infty$.
\end{theorem}

\subsection{The binary obstruction}

We may work with a connected component, since restricting the flow cannot
increase its rank. A loop at a cubic vertex would leave a single nonzero
term in its balance equation. Also, two occurrences of the same direction
would have sum of norm zero or two. Thus each column of $H$ has exactly
three nonzero entries, each equal to $1$ or $-1$. Call the support of such
a column a \emph{triple}. We often use the same letter for a direction
and its chosen unit representative. The signs in a triple's equation
are unique up to simultaneous reversal, since any two representatives
are independent.

Let $W\subseteq\F_2^m$ be the span of the columns of $H$ reduced modulo
two, and put
\[
    s=\dim W\le r(f),\qquad V=\F_2^m/W,\qquad y_i=e_i+W.
\]
The three $y_i$ belonging to a triple sum to zero. If a linear map
$V\to\F_2^2$ is nonzero on each $y_i$, applying it to the edge labels
gives a nowhere-zero $\F_2^2$-flow, hence a nowhere-zero $4$-flow.

\begin{lemma}\label{lem:cubic-zero}
Under either hypothesis of Theorem~\ref{thm:cubic}, every $y_i$ is nonzero.
\end{lemma}
\begin{proof}
Otherwise some set of at most $s$ distinct triples has symmetric difference
$\{i\}$. Its size is odd, so it consists of three or five triples.

With three triples there are two possibilities, according as $i$ occurs
three times or once. In the first, the triples are
$\{x,a,b\},\{x,b,c\},\{x,c,a\}$, with $x=u_i$.
Modulo the real line spanned by $x$, the images of $a,b,c$ are nonzero
and equal up to sign. Choose their signs to make the images equal.
Then $a-b,b-c,c-a$ are each $\pm x$, though their sum is zero.
In the second possibility the triples are
$\{a,b,c\},\{a,b,d\},\{c,d,x\}$. Up to sign, $c,d$ must be
$a+b,a-b$ in some order. The last triple would make $x$ parallel
to $a$ or $b$.

Five triples arise only under the strict convexity hypothesis. Two
distinct triples cannot share two labels, since then both $a+b$ and
$a-b$ would be unit vectors with unit midpoint $a$. Write $d_j$ for
the number of the five triples containing $j$. We have
\[
  \sum_j d_j=15,\qquad \sum_j\binom{d_j}{2}\le 10.
\]
Only $d_i$ is odd. If $d_i=5$, the second sum is at least $10+5$.
If another degree is four, it contributes six, and the remaining
eleven incidences contribute at least five more. Thus we have either $d_i=3$ with six other
labels of degree two, or $d_i=1$ with seven other labels of degree two.

If $d_i=3$, write the three equations through $x=u_i$ as
$x+a_j+b_j=0$ for $1\le j\le3$. Each of the remaining two triples
uses one label from each pair. Interchanging $a_j,b_j$ where needed,
their equations become
$\sum_j s_j a_j=\sum_j t_j b_j=0$, with signs $s_j,t_j$.
After a global reversal the sign lists differ in at most one position.
Substitution gives
$(\sum_j t_j)x=-\sum_j(t_j-s_j)a_j$.
The coefficient of $x$ is odd, while the right side is zero or parallel
to one $a_j$, a contradiction.

If $d_i=1$, form a graph on the five triples, joining the two occurrences
of each repeated label. This simple graph has degrees $3,3,3,3,2$.
It is $K_4$ with an edge $AB$ subdivided by a vertex $F$, as is seen
by taking its complement. Removing $F$ leaves three paths between the
other two vertices $C,D$, namely $CD,CAD,CBD$. On each path, cancellation
of all shared labels prescribes a relative sign for the equations at
$C,D$. Choose the sign prescribed by at least two paths. The internal
signs can then be chosen to cancel all but at most one shared label.
Summing the four equations off $F$ gives a signed sum of the two unit
vectors on $AF,BF$ equal to zero or to twice a signed unit vector.
The first is impossible by independence and the second by strict
convexity.
\end{proof}

A \emph{Fano plane} here means all seven nonzero vectors of a
three-dimensional binary subspace. Its lines are the triples summing
to zero. For a set $S$ of distinct nonzero binary vectors, write
$\nu(S)=|S|-\dim\langle S\rangle$.

\begin{lemma}\label{lem:cubic-fano}
Suppose no linear map $\langle S\rangle\to\F_2^2$ is nonzero on all
of $S$. Then $\nu(S)\ge4$. If in addition $\nu(S)\le5$ and the
lines in $S$ form a connected hypergraph on $S$, then $S$ contains a Fano plane.
\end{lemma}
\begin{proof}
If $a,b\in S$ are distinct and $x=a+b\notin S$, project modulo
$\langle x\rangle$ and keep the distinct images. None is zero, and
any successful map on the images would pull back. The dimension drops
by one and at least two points merge, so the nullity cannot increase.
Iterating leaves the nonzero points of a subspace of dimension $d\ge3$.
Their nullity is $2^d-1-d\ge4$.

Assume now that the lines connect $S$. Choose two intersecting lines.
Such a pair exists by connectedness, since a single line admits the
required map. The four points in their
symmetric difference sum to zero. Together with their three pair sums
they form a Fano plane. If a pair sum $x$ is missing, projection as above
merges at least two pairs, decreasing the nullity by at least one.
This proves the assertion for nullity four.

For nullity five the projected set has nullity four. Its lines still
connect it, since a line projects to a line when $x\notin S$. It
therefore contains a Fano plane. The seven points of the plane already
support four independent relations, so no further point can lie on any line.
Consequently the image consists of exactly seven points, and $S$
has nine points in dimension four.

The six missing nonzero vectors contain no line, since quotienting by
the span of such a line would give the desired map. They all take value
one under some linear functional. Indeed, failure would give an odd
dependency among them. A shortest odd dependency is minimal, so it has
size at most five. With no line it must be a basis of four vectors and
their sum. The ten pair sums of these five vectors are distinct and
exhaust all remaining nonzero vectors, leaving no choice for the sixth
without forming a line. The kernel of the functional now supplies a
Fano plane in $S$.
\end{proof}

\subsection{Recovering the signed equations}

\begin{proof}[Proof of the bounds in Theorem~\ref{thm:cubic}]
Suppose $G$ has no nowhere-zero $4$-flow. Put $S=\{y_i:1\le i\le m\}$
and $b=m-|S|$. By Lemma~\ref{lem:cubic-zero}, all $y_i$ are nonzero.
Each vertex triple maps to a line, since its three images sum to zero
and none vanishes. Adjacent vertices have a common
edge label. Hence the lines connect $S$. Since the $y_i$ span $V$,
Lemma~\ref{lem:cubic-fano} yields
\[
     4\le \nu(S)=s-b\le 5
\]
and a Fano plane $P\subseteq S$. Choose one label for each point of $P$.
The binary relations on these seven labels form a four-dimensional
subspace of $W$.

\smallskip
\noindent\textit{A repeated point.}
If $b>0$, then $b=1$, $s=5$ and the norm is strictly convex.
The relation between the two copies, together with the four relations
on $P$, spans $W$. If the repeated point lay outside $P$, its
two copies would occur together in every triple using either, forcing
the third image to be zero. Hence the repeated point lies in $P$,
and the spanning relations leave no label outside $P$.
Write $x,x'$ for the two labels of the repeated point. At most one
distinct triple projects onto each line of $P$, since two such triples
would share at least two labels.

Express the binary relation supported on $x,x'$ as a sum of distinct
triples. Exactly two of the three lines through the repeated point
occur, one using each copy. Their other four labels are distinct.
Of the four lines avoiding that point, exactly two must occur. Indeed
the number must be even, and the sum of all four is zero. Each of these
two lines meets both chosen lines through the repeated point. Their
symmetric difference is precisely the four other labels of the chosen
lines, so their common point is a fifth label $y$. We can therefore write
the four equations, after choices of signs, as
\begin{equation}\label{eq:cubic-four}
 x+a+b_1=0,\quad x'+c+d=0,\quad
 y+\sigma a+\tau c=0,\quad y+\mu b_1+\eta d=0,
\end{equation}
where $\sigma,\tau,\mu,\eta\in\{1,-1\}$. Substitution gives
\[
 \mu x+\eta x'=-(\sigma+\mu)a-(\tau+\eta)c.
\]
The right side is zero or twice one of $\pm a,\pm c,\pm y$.
By independence and strict convexity the left side has norm strictly
between zero and two.

\smallskip
\noindent\textit{Labels outside the plane.}
We now have $b=0$. The projection of $W$ to the coordinates outside $P$
has dimension at most one. If any such labels occur, connectedness
gives a triple meeting both parts. It uses exactly two outside labels,
since two points of $P$ determine a line of $P$. Every triple meeting
the outside uses this same pair. Here $s=5$, so strict convexity
allows only one such triple. The triples within $P$ thus have binary
rank four and real rank four, since the extra column adds one to both.
Any integer solution with magnitudes $1,2,3$ on the plane extends to
the extra triple, using $1=2-1$, $2=1+1$ or $3=1+2$ and adjusting signs.

\smallskip
\noindent\textit{The real rank on the plane.}
It remains to handle the seven labels of $P$. Their triples have binary
rank four. When $r(f)\le4$ their real rank is already four. In the
strictly convex case, fix four binary independent triples. Any further
distinct triple has a minimal binary dependency with some of these
four. The dependency has even size, hence size four. The four lines
have six points each used twice, since a point lies on only three
lines of $P$. Thus their equations have the form
\eqref{eq:cubic-four} with $x'=x$. The displayed substitution forces
$\mu=-\eta$ since $x$ is parallel to none of $a,c,y$, then
$\sigma=-\mu$ and $\tau=-\eta$ by independence of $a,c$.
So the fourth equation follows formally from the first three over
$\R$. Repeated triples contribute only proportional columns. This
proves the real rank assertion in all cases.

\smallskip
\noindent\textit{An integer assignment.}
Among four binary independent lines of $P$, three pass through one
point $x$. Otherwise the six pairwise intersections would be distinct and
each of those six labels would occur twice, giving a dependency. The fourth line meets these three in distinct points, as in Figure~\ref{fig:fano}. Choose signs and names so that the
equations become
\[
  x+a_j+b_j=0\quad(1\le j\le3),\qquad
  \sum_{j=1}^3 s_j a_j=0.
\]
Up to permutation and global reversal of the last equation, the two
possibilities have the following integer solutions.
\[
\begin{array}{c|c|c|c}
 (s_1,s_2,s_3)&x&(a_1,a_2,a_3)&(b_1,b_2,b_3)\\ \hline
 (+,+,+)&1&(1,1,-2)&(-2,-2,1)\\
 (+,+,-)&1&(1,1,2)&(-2,-2,-3)
\end{array}
\]
These four signed equations span all vertex equations on the plane
over $\R$. Undoing the sign choices and extending to the extra pair
if present gives a nowhere-zero $4$-flow, a contradiction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.94]
 \foreach \i/\angle in {1/90,2/210,3/330}{
  \coordinate (b\i) at (\angle:1.85);
  \coordinate (a\i) at ({\angle+180}:.925);
 }
 \draw[black!65,line width=.7pt] (b1)--(b2)--(b3)--cycle;
 \draw[black,dashed,line width=1.2pt] (0,0) circle (.925);
 \foreach \i/\angle in {1/90,2/210,3/330}{
  \draw[black,line width=1.65pt] (b\i)--(a\i);
  \fill[black] (a\i) circle (2pt) (b\i) circle (2pt);
  \node at (\angle:2.14) {\(\smash{b_{\i}}\)};
  \node[fill=white,inner sep=.6pt] at ({\angle+180}:1.22) {\(\smash{a_{\i}}\)};
 }
 \fill[black] (0,0) circle (2.2pt);
 \node[inner sep=.3pt,fill=white] at (-.19,-.38) {\(x\)};
\end{tikzpicture}
\caption{The seven lines of the Fano plane. The three medians meet at \(x\). The dashed circle is also a line, meeting them at \(a_1,a_2,a_3\). These four highlighted lines give exactly the four equations used for the integer assignment. The three sides of the triangle are the remaining lines.}
\label{fig:fano}
\end{figure}

\subsection{Five members and two sharp ranks}\label{sec:cubic-sharp}

Miraftab and Ulyanov \cite[Theorem~5.1]{MU} construct a unit flow on the
Petersen graph with coplanar spokes in every norm on \(\R^3\).
For sharpness we use a different construction from the same paper.
On pages~14--15 they apply the point assignment to an oriented
five-member cover of the Petersen graph, following Ulyanov
\cite[Section~5.2]{Uly}. The same rank bounds hold for every such cover.

\begin{theorem}\label{thm:fivecover}
Let \(G\) be cubic with an oriented five-member cycle double cover
and no nowhere-zero \(4\)-flow. Then
\[
 \rho_{\ell_1^3}(G)=\rho_{\ell_\infty^3}(G)=5,\qquad
 \rho_X(G)=6\quad\text{for strictly convex } X \text{ with } \dim X\ge4.
\]
For each such cover, the formal balance columns of Lemma~\ref{lem:coverrank} span the
entire real cycle space of \(K_5\).
\end{theorem}
\begin{proof}
Every four-dimensional normed space contains five points at mutual
distance one by Makeev's theorem \cite{Makeev}. Apply this in a
four-dimensional subspace of \(X\), as in \cite[pp.~14--15]{MU}.
Lemma~\ref{lem:coverrank} gives rank at most six. Strict convexity and
Theorem~\ref{thm:cubic} force equality. In particular, using Euclidean
space shows that the formal columns already have rank six. After padding
missing pairs by zero rows they lie in the six-dimensional cycle space
of \(K_5\), so they span it.

In \(\ell_1^3\) and \(\ell_\infty^3\) take the equilateral sets of
\cite[p.~15]{MU}. In each set four points form a parallelogram and the
fifth lies outside its plane. The first four give four directions,
the two sides and two diagonals. The fifth adds four more. These eight
directions span three dimensions, so their relation space has dimension
\(8-3=5\). The balance columns lie in it, and Theorem~\ref{thm:cubic}
excludes rank at most four.
\end{proof}

To see sharpness, write \(U_i,V_i\) for the outer and inner vertices of
the Petersen graph, with indices modulo five. The spokes are \(U_iV_i\),
the outer edges have step one and the inner edges step two. A \(4\)-flow would give
a proper three-edge-colouring, so the complement of each colour class
would consist of even cycles. A perfect matching uses one, three or five
spokes. Three would require the two remaining indices to differ by both
\(\pm1\) and \(\pm2\) modulo five. Five leave two pentagons. With just
one spoke, call it \(U_0V_0\), the other matching edges are forced on
the two remaining paths. In this case the complement contains the pentagon \(U_0U_1V_1V_4U_4U_0\). This proves
the sharpness assertions of Theorem~\ref{thm:cubic}.

\subsection{Sharpness on an infinite family}\label{sec:pull}

For loopless cubic graphs \(G,J\), a \emph{strong \(J\)-colouring} maps
the three edges at each \(v\) bijectively onto a star at a vertex \(h(v)\)
of \(J\). The image stars at the ends of each edge are either identical
or have just one edge in common, and the edges of the first kind form
a cut \(\delta(A)\). If two vertices of \(J\) have identical stars,
choose the same representative for both.

\begin{proposition}\label{prop:pull}
If \(G\) has a strong \(J\)-colouring, then \(\rho_X(G)\le\rho_X(J)\)
for every normed space \(X\). In particular the rank equalities of
Theorem~\ref{thm:fivecover} hold for every strongly Petersen-colourable
cubic graph without a nowhere-zero \(4\)-flow.
\end{proposition}
\begin{proof}
In the pullback of Fu et al.~\cite[Theorem~2.1]{Fu}, also used for
arbitrary norms in \cite[p.~23]{MU}, the incidence signs copied from
\(h(v)\) are all reversed at \(v\in A\). This makes opposite signs at
the two ends of each edge. With the same representatives and zero
rows for unused directions, the new balance column at \(v\) is
\((-1)^{\mathbf 1_A(v)}H_{\cdot,h(v)}\). Hence rank cannot increase.
For \(G\) without \(\nz{4}\), take \(J\) to be the Petersen graph.
Theorem~\ref{thm:fivecover} gives the upper bounds for \(J\) and
Theorem~\ref{thm:cubic} gives the matching lower bounds for \(G\).
\end{proof}

Start with the Petersen graph. Given the current graph, take two copies, delete the same vertex from each and join corresponding exposed neighbours. The new graph inherits a strong Petersen-colouring. Give each new edge the colour of the deleted edge it replaces, and complement the cut shore in the second copy. This makes all three new edges cross the cut, exactly as required by the equal image stars. The initial colouring is the identity, allowing the empty cut.

A nowhere-zero \(\F_2^2\)-flow on the new graph would give one on the old graph by contracting either half. The operation preserves simplicity and three-edge-connectivity. Indeed, a cut leaving one half intact is a cut of the old graph after contraction. A cut splitting both halves crosses at least two internal edges of each half, since the two pieces of a split half had cuts of size at least three before the deletion and only three incidences were lost in total. Starting at order ten, the order changes from \(n\) to \(2n-2\) each time. Thus both sharp ranks occur at unbounded order.

\section{Two hubs and two matchings}\label{sec:wheel}

For \(n\ge3\), the alternating double wheel \(\AW_{2n}\) has a rim
\(a_1b_1a_2b_2\cdots a_nb_n a_1\) and two hubs \(x,y\).
The spokes join \(x\) to the \(a_i\) and \(y\) to the \(b_i\).
Luo et al.~\cite{LM} showed that this graph admits a nowhere-zero
\(3\)-flow exactly when \(3\mid n\). Fu et al.~\cite[Theorem~4.1]{Fu}
constructed a circular \((3+1/(2k+1))\)-flow for \(n=3k+2\).
The bound is sharp, and the other residue class has a different denominator.

\begin{theorem}\label{thm:wheel}
For \(k\ge1\),
\[
 \phi_c(\AW_{6k})=3,\qquad
 \phi_c(\AW_{6k+2})=3+\frac1k,\qquad
 \phi_c(\AW_{6k+4})=3+\frac1{2k+1}.
\]
\end{theorem}

The proof uses two matchings. The first records which edges carry large
values. The second determines how much freedom remains in those values.
Figure~\ref{fig:matchwheel} illustrates their different roles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.85cm,y=.76cm,line cap=round,line join=round,
  regular/.style={draw=black!47,line width=.65pt},
  marked/.style={draw=black,line width=1.9pt},
  selected/.style={draw=black,line width=1.9pt}]
\foreach \panel/\offset in {1/0,2/6.52}{
 \begin{scope}[xshift=\offset cm]
  \coordinate (X) at (0,1.80);
  \coordinate (Y) at (0,-1.80);
  \foreach \i in {1,...,5}{
   \coordinate (a\i) at ({1.12*(\i-3)-.28},.52);
   \coordinate (b\i) at ({1.12*(\i-3)+.28},-.52);
   \draw[regular] (X)--(a\i)--(b\i)--(Y);
  }
  \foreach \i/\j in {1/2,2/3,3/4,4/5}
   \draw[regular] (b\i)--(a\j);
  \draw[regular,rounded corners=5pt] (b5)--(2.92,-.52)--(2.92,-2.61)
     --(-2.92,-2.61)--(-2.92,.52)--(a1);
  \ifnum\panel=1
   \foreach \i in {1,2}{\draw[marked] (X)--(a\i) (Y)--(b\i);}
   \foreach \i in {3,4,5}{\draw[marked] (a\i)--(b\i);}
   \node[black] at (0,-3.10) {\small Heavy edges, \(h=2\)};
  \else
   \foreach \i in {1,...,5}{\draw[selected] (X)--(a\i) (Y)--(b\i);}
   \node[black] at (0,-3.10) {\small Second matching, \(t=5\)};
  \fi
  \foreach \i in {1,...,5}{
   \fill[black] (a\i) circle (2pt) (b\i) circle (2pt);
  }
  \fill[black] (X) circle (2.5pt) (Y) circle (2.5pt);
  \node[above,inner sep=5pt] at (X) {\small \(x\)};
  \node[below,inner sep=4pt] at (Y) {\small \(y\)};
 \end{scope}
}
\end{tikzpicture}
\caption{Two choices on \(\AW_{10}\). Each covers every rim vertex exactly
once, with no restriction at the hubs. Together they give a circular
\(10/3\)-flow. Both heavy spokes at \(x\) carry \(2\), and the other three
carry \(4/3\) each.}\label{fig:matchwheel}
\end{figure}

\subsection{The matching interval}

Let \(G\) be a connected bridgeless loopless graph with two distinct vertices
\(x,y\), called hubs. Assume that \(C=G-\{x,y\}\) is nonempty and bipartite,
that all its vertices have degree three in \(G\), and that there is at most
one edge \(xy\). Write \(G_0\) for \(G\) with that edge removed if present.
Choose a bipartition \((A,B)\) of \(C\), independently on each component.
Orient the edges of \(G_0\) out of \(A\) and into \(B\).
For a real edge assignment \(p\) on \(G_0\), let \(L(p)\) be its net
\emph{inflow} at \(x\), and put
\[
 \Delta=L(\mathbf 1)=|E(A,\{x\})|-|E(B,\{x\})|.
\]
Consider
\[
 \mathcal P=\left\{p\in[0,1]^{E(G_0)}:
              \sum_{e\ni v}p_e=1\text{ for each } v\in V(C)\right\},
 \qquad L(\mathcal P)=[a,b].
\]
Here an integral point of \(\mathcal P\) is a matching covering every vertex
of \(C\) after splitting each hub into separate leaves, one per incident edge.
We use the word matching in this sense below.

\begin{lemma}\label{lem:matchinterval}
The endpoints \(a,b\) are integers, and every integer of \([a,b]\) is attained
by a matching. Moreover,
\[
     a<\frac{\Delta}{3}<b,\qquad
     b-\frac{\Delta}{3}\le 2\left(\frac{\Delta}{3}-a\right).
\]
\end{lemma}
\begin{proof}
The constant assignment \(1/3\) lies in \(\mathcal P\).
The degree equations at the vertices of \(C\) are signed rows of the
oriented incidence matrix. They remain so when we append \(L(p)=h\).
Total unimodularity gives integral extrema without the extra row and
an integral point in every nonempty slice with integer \(h\).
Since \(G_0\) has an \(x\)--\(y\) path, we can perturb the constant
assignment in either direction along this path, using signs from the
orientation. This proves both strict inequalities.
Finally \((\mathbf 1-p)/2\) belongs to \(\mathcal P\) whenever \(p\) does.
Taking \(L(p)=b\) gives \((\Delta-b)/2\ge a\), as claimed.
\end{proof}

\subsection{Recovering the circular flow}

A circular \(r\)-flow may be viewed as a signed flow with absolute values
in \([1,r-1]\). A cubic vertex forces \(r\ge3\).
For \(0\le\varepsilon<1\), orient a circular \((3+\varepsilon)\)-flow
positively. At each cubic vertex one edge carries the sum of the other
two. This \emph{heavy} edge has value in \([2,2+\varepsilon]\), and
the two light edges have values in \([1,1+\varepsilon]\).
The intervals are disjoint. At the two ends of any edge of \(C\), the local heavy edges point in at one end and out at the other. For a light edge this follows because both local light edges point opposite to the heavy one. Thus we may take \(A\)
to consist of the vertices where the heavy edge points in.

Relative to the orientation of \(G_0\) fixed above, every such flow has
the form
\begin{equation}\label{eq:matchingflow}
             f=\mathbf 1-3M+\varepsilon(p-M),
       \qquad M\in\mathcal P\cap\Z^{E(G_0)},\quad p\in\mathcal P .
\end{equation}
Indeed, \(M\) is the indicator of the heavy edges. For
\(\varepsilon>0\) take \(p_e=(|f_e|-1)/\varepsilon\) on light edges
and \(p_e=(2+\varepsilon-|f_e|)/\varepsilon\) on heavy edges.
Conservation gives the degree equations for \(p\). When \(\varepsilon=0\),
any \(p\in\mathcal P\) works. Conversely, any such \(M,p\) yield the
required bounds and conservation on \(C\), even at \(\varepsilon=1\).
Writing \(h=L(M)\) and \(t=L(p)\), we need only account for the inflow
\begin{equation}\label{eq:hubvalue}
            L(f)=\Delta-3h+\varepsilon(t-h).
\end{equation}
The inflow at \(y\) is its negative. In particular the two choices
\(h\in[a,b]\cap\Z\) and \(t\in[a,b]\) are independent.

\begin{theorem}\label{thm:hub}
For each bipartition of \(C\), interchange its two sides globally if necessary
so that \(\Delta=3j\) or \(3j+1\) for an integer \(j\). Assign it the value
\[
\begin{array}{c|cc}
 &\Delta=3j&\Delta=3j+1\\ \hline
 xy\notin E(G)&3&\displaystyle 3+\frac{1}{j-a}\\[6pt]
 xy\in E(G)&\displaystyle 3+\frac{1}{\max\{j-a,b-j\}}&3 .
\end{array}
\]
Then \(\phi_c(G)\) is the minimum of these values over all bipartitions.
\end{theorem}

\begin{proof}
Interchanging the sides globally amounts to reversing the whole flow,
which preserves its absolute values.
First suppose \(xy\notin E(G)\), so \eqref{eq:hubvalue} must vanish.
When \(\Delta=3j\) take \(h=j\) and \(\varepsilon=0\).
Now let \(\Delta=3j+1\). There are two edge-disjoint \(x\)--\(y\)
paths in \(G_0=G\). Perturbing \(1/3\) by \(1/3\) on each, in the
direction that decreases \(L\), gives \(a\le j-1/3\), hence \(a\le j-1\).
Choosing \(h=j\) and \(t=a\) realizes \(\varepsilon=1/(j-a)\).
For necessity, if \(h\le j\) then
\[
          1\le\Delta-3h=\varepsilon(h-t)\le\varepsilon(j-a).
\]
If \(h\ge j+1\), Lemma~\ref{lem:matchinterval} gives
\[
       2\le 3h-\Delta=\varepsilon(t-h)
           \le \varepsilon(b-j-1)\le 2\varepsilon(j-a).
\]

Now suppose \(xy\in E(G)\). We need \(1\le|L(f)|\le2+\varepsilon\),
since the edge \(xy\) can then balance both hubs. For \(\Delta=3j+1\)
take \(h=j\), \(\varepsilon=0\). For \(\Delta=3j\), put
\(D=\max\{j-a,b-j\}\ge1\). Equation~\eqref{eq:hubvalue} becomes
\[
               L(f)=(3+\varepsilon)(j-h)+\varepsilon(t-j).
\]
If \(\varepsilon D<1\), the absolute value is less than one for \(h=j\)
and greater than \(2+\varepsilon\) otherwise. Equality
\(\varepsilon D=1\) works with \(h=j\) and \(t\) a farthest endpoint.
All constructions have \(\varepsilon\le1\), and every smaller value
would induce one of the bipartitions considered above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wheel}]
Choose \(A=\{a_1,\ldots,a_n\}\). Then \(\Delta=n\) and
\([a,b]=[0,n]\), since we can use a perfect matching of the rim or all
spokes. For \(n=3k+2\) reverse the bipartition. We then have
\(\Delta=3(-k-1)+1\) and \(a=-n\), giving \(j-a=2k+1\).
The remaining cases follow directly from Theorem~\ref{thm:hub}.
\end{proof}

\section{One circular flow number, three ranks}\label{sec:three}

Thomassen~\cite{Th} gave examples admitting a Euclidean plane unit flow
but no nowhere-zero \(3\)-flow. In the other direction, Fu et al.~\cite{Fu}
and Miraftab and Ulyanov~\cite[Corollary~3.6]{MU} disprove
\cite[Conjecture~5.3]{Li} with graphs that admit no such unit flow even
as \(\phi_c\) decreases to three. We ask how much the answer can vary
when we hold \(\phi_c\) fixed. Write \(\rho=\rho_{\ell_2^2}\).

\begin{theorem}\label{thm:three}
For every integer \(n\ge2\) there are three simple, planar,
\(3\)-edge-connected graphs with the following parameters.
\[
\begin{array}{lccc}
\toprule
 &G_n&Q_n&R_n\\
\midrule
\text{Number of vertices}&4n+2&2n+2&2n+17\\
\text{Circular flow number}&3+1/n&3+1/n&3+1/n\\
\text{Minimum rank }\rho&\infty&3&4\\
\bottomrule
\end{array}
\]
Here \(G_n\) is the graph of Miraftab and Ulyanov \cite[Corollary~3.6]{MU}.
It admits no unit flow in any strictly convex plane. Both \(Q_n\) and
\(R_n\) admit unit flows in every normed plane.
\end{theorem}

We pass from \(G_n\) to \(Q_n\) by contracting two cycles. In \(Q_n\)
one edge has no cubic endpoint. This edge is the key to the difference
between ranks three and four.

\subsection{The contribution of a cubic vertex}

In a strictly convex plane a unit vector \(u\) belongs to a unique
unordered unit triple \(u+v+w=0\). The hexagons
\(\{\pm u,\pm v,\pm w\}\) partition the unit circle by Miraftab and
Ulyanov \cite[Lemma~3.3 and p.~8]{MU}, extending the \(\ell_p\)
case \cite[Lemma~4.3]{Fu}. Thus each connected component induced by
cubic vertices uses just one hexagon on its incident edges. Reorient
these edges so that their values belong to \(\{u,v,w\}\). Every cubic
vertex using this hexagon is a source or a sink, since the unique
relation on the three labels is proportional to \((1,1,1)\).

\begin{lemma}\label{lem:cubiccover}
Suppose every edge of \(G\) has a cubic endpoint. A Euclidean planar
unit flow using at most two hexagons implies a nowhere-zero \(3\)-flow.
The same conclusion holds for any Euclidean planar unit flow of
balance rank at most three on such a graph.
\end{lemma}
\begin{proof}
Orient the edges as above, separately in each hexagon.
For a Euclidean unit triple summing to zero and integers \(d_1,d_2,d_3\),
\[
 \|d_1u+d_2v+d_3w\|^2
   =\sum_i d_i^2-\sum_{i<j}d_id_j
   \equiv(d_1+d_2+d_3)^2\pmod3.
\]
Suppose first there are at most two hexagons. Let \(g_1,g_2\) be the
integer divergences of the two oriented edge sets, using zero for an
absent set. At every vertex the two vector contributions are opposite.
The same holds for any integer linear combination of the vertex
equations. Applying the displayed identity gives
\[
      (z\cdot g_1)^2=(z\cdot g_2)^2
                 \quad\text{in }\F_3\quad(z\in\F_3^{V(G)}).
\]
The linear forms have the same kernel, so both vanish or they differ
by a factor \(1\) or \(-1\). Reversing one set if necessary gives a
modulo-three orientation.

Each hexagon supplies a column of \(H\) from a cubic vertex, supported
on its three rows and equal there to \((1,1,1)^{\mathsf T}\) up to sign.
These columns are independent. At rank at most three the only remaining
case is exactly three hexagons, when these columns span the column space.
The three entries within each hexagon therefore agree at every vertex.
The divergence of each set is divisible by three, which finishes the proof.
\end{proof}

\subsection{Contracting two cycles and replacing one edge}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
\step{The starting graph.}
We recall just enough of \cite[Corollary~3.6 and Fig.~6]{MU} to specify
the contraction. The graph \(G_n\) has two disjoint cycles
\(ex_1\cdots x_ne\) and \(fz_1\cdots z_nf\), the edge \(ef\), and
\(n\) adjacent pairs \(a_i,b_i\) with both vertices joined to \(x_i,z_i\).
Miraftab and Ulyanov prove simplicity, planarity, the stated circular
flow number and nonexistence in strictly convex planes.

For connectivity, a cut splitting both cycles uses at least four edges.
Splitting only one costs two cycle edges and at least one edge on a path
to the other cycle. If neither splits, separating the cycles costs at
least \(n+1\) edges. With the cycles together, separating one or both
vertices of any pair from them costs at least three edges.

\step{The contraction.}
Contract the cycles to \(x,y\) and discard loops. The graph \(Q_n\)
consists of \(n\) copies of \(K_4\) sharing the single edge \(xy\).
It is simple, planar and still \(3\)-edge-connected, since every cut
lifts to a cut of \(G_n\). In Theorem~\ref{thm:hub} each pair has
one vertex on each side of its bipartition, both adjacent to \(x\).
Thus \(\Delta=0\). A matching can pair the vertices with each other
or with opposite hubs in either order, contributing \(0,1,-1\) to
\(L\). Hence \([a,b]=[-n,n]\) and \(\phi_c(Q_n)=3+1/n\). Taking
\(h=0,\ t=n\) in \eqref{eq:hubvalue} gives an optimum with value
one on \(x\to y\).

\step{Where the unit flow comes from.}
Orient the edges at \(a_i\) outwards and those at \(b_i\) inwards.
Give the pair a unit triple \(u+v+w=0\), using \(u\) on \(a_i b_i\).
Sending \(v\) to \(x\) and taking \(w\) from \(x\) contributes \(v-w\)
to the inflow at \(x\). Using the same label at \(x\) twice contributes
zero. In either case \(y\) gets the opposite contribution.

First suppose the plane is strictly convex. For each unit \(u\), order
the other two labels by \(\det(u,v)>0\). They vary continuously by
uniqueness and compactness. Thus \(D(u)=v-w\) is continuous and odd,
with \(\|D(u)\|=\|u+2v\|\ge1\). Move \(u'\) from \(u\) to \(-u\) on the
unit circle. The norm of \(D(u)+D(u')\) goes from at least two to zero,
so it takes the value one. Give two pairs these contributions, and use
the first triple with zero contribution on all remaining pairs. Put the
sum on \(x\to y\).

For an arbitrary norm take a limit of this construction for the strictly
convex norms \((\|\cdot\|^2+\delta\|\cdot\|_2^2)^{1/2}\) as
\(\delta\downarrow0\), with any auxiliary Euclidean norm. Both triples
converge along a common subsequence, and the prescribed assignments
persist. The cubic columns cancel in pairs and span at most two
dimensions, one per triple. Any coincident directions only merge signed rows. The opposite hub columns add at most one.
In the Euclidean plane Theorem~\ref{thm:two} excludes rank two or less,
since \(\phi_c(Q_n)>3\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=1cm,line width=.8pt,draw=black,
pt/.style={circle,fill=black,inner sep=1.85pt},font=\small]
\node[pt,label=below:$x$] (xo) at (-4,0) {};
\node[pt,label=below:$y$] (yo) at (-2,0) {};
\draw[black,line width=1.65pt] (xo)--(yo);
\draw[-{Latex},black,thick] (-1.5,0)--(-.4,0);
\node[pt,label=below:$x$] (x) at (0,0) {};
\node[pt,label=below:$a$] (a) at (1.25,0) {};
\node[pt,label=above:$b$] (b) at (2.65,.68) {};
\node[pt,label=below:$c$] (c) at (2.65,-.68) {};
\node[pt,label=below:$y$] (y) at (4.6,0) {};
\draw[black,line width=1.65pt] (x)--(a);
\draw (a)--(b) (a)--(c);
\foreach \v in {b,c}{\draw (\v) to[bend left=16] (y) (\v) to[bend right=16] (y);}
\end{tikzpicture}
\caption{The first step from \(Q_n\) to \(R_n\). The two bold edges
carry the same value. To finish, replace each of \(b,c\) by a cube
minus a vertex, attaching the three incident edges to the three exposed
neighbours.}\label{fig:replacement}
\end{figure}

\step{Forcing the fourth equation.}
Replace \(xy\) as in Figure~\ref{fig:replacement}, including the two
cube expansions. The resulting graph \(R_n\) has fifteen new vertices.
It is simple, and it is planar since the three attachment points of each
cube lie on a common face and either cyclic order is available.

In the intermediate multigraph any cut separating \(x,y\) meets two
edge-disjoint paths per old pair. With \(x,y\) together, separating
any nonempty subset of \(\{a,b,c\}\) costs at least three edges, as does
separating vertices of an old pair. Each expansion preserves this bound.
Indeed, a cut of size at most two splitting a cube minus a vertex would
use at least two internal edges, since that subgraph is connected and
each edge lies on an intact square. There could be no other crossings.
The exterior is connected, since deleting a cubic vertex cannot disconnect
a \(3\)-edge-connected graph. Placing the deleted cube vertex on the
exterior side would give a cut of size at most two in the full cube,
which is impossible. A cut leaving the expansion intact contracts back.

Any flow on \(R_n\) descends to \(Q_n\). Put the value of \(xa\) on
\(xy\) and sum conservation over the new vertices to check \(y\).
Conversely, suppose the value \(t\) on \(x\to y\) completes to an
admissible triple \(t+s+r=0\). Direct \(xa,ba,ca\) into \(a\) with
values \(t,s,r\), respectively. Direct both edges from each of \(b,c\)
towards \(y\) and give them the remaining two values of the triple.
To expand a vertex, colour cube edges by coordinate and orient the cube
from one bipartition class to the other with the deleted vertex a sink.
Assign the triple to the colours to preserve the three exposed labels.

For the scalar optimum take \((t,s,r)=(1,1,-2)\), proving
\(\phi_c(R_n)=3+1/n\). For unit flows use Section~\ref{sec:palette}
to complete \(t\) in any normed plane. All new vertices use a single
triple, so their columns span at most one dimension. All old columns
except possibly \(y\) are unchanged after zero padding, and the sum of
all columns is zero. Thus the rank is at most four. Now every edge has
a cubic endpoint. Lemma~\ref{lem:cubiccover} excludes Euclidean rank
at most three because \(\phi_c(R_n)>3\).
\end{proof}

\subsection{Which collections of rims admit unit flows?}

Let \(W(n_1,\ldots,n_s)\) be obtained from disjoint copies of
\(\AW_{2n_i}\) by identifying all the hubs named \(x\), and likewise all
the hubs named \(y\). Write \(W^+(n_1,\ldots,n_s)\) when we also add
the edge \(xy\). Each parameter counts the spokes at one hub on that rim.

The closing remark of Fu et al.~\cite[p.~11]{Fu} asks for graphs with \(3<\phi_c<4\) admitting plane unit flows for every \(\ell_p\) norm. For the graphs built from several rims we can give a full classification. The answer needs only the number of rims and the number of exceptional rims, those with \(3\nmid n_i\).

\begin{theorem}\label{thm:rims}
Let \(n_i\ge3\), let \(s\ge1\) be the number of rims and let \(b\) be the number of exceptional rims. The minimum Euclidean plane rank is given by the following table.
\[
\begin{array}{@{}llc@{}}
\toprule
 \text{Graph}&\text{Condition}&\rho\\ \midrule
 W(n_1,\ldots,n_s) & b\ne1 & 1\\
                    & b=1,\ s\le2 &\infty\\
                    & b=1,\ s\ge3 &4\\ \midrule
 W^+(n_1,\ldots,n_s)& b\ge1&1\\
                    & b=0,\ s=1&\infty\\
                    & b=0,\ s\ge2&3\\ \bottomrule
\end{array}
\]
Every finite entry is also an upper bound in every normed plane. Thus within these two families, existence in the Euclidean plane is equivalent to existence in every normed plane.
\end{theorem}

\begin{proof}
\step{When a \(3\)-flow suffices.}
In a modulo-three orientation each rim contributes either \(n_i\) or \(-n_i\) to the inflow at \(x\), with the opposite at \(y\). These signs may be chosen independently. An edge \(xy\) contributes one more freely signed unit. Modulo three the number of nonzero contributions is \(b\) or \(b+1\), respectively. They can sum to zero unless there is exactly one. Indeed, pairs cancel and three equal signs sum to zero. Section~\ref{sec:palette} gives rank one in all these cases, and cubic vertices exclude rank zero.

\step{The small obstructions.}
Suppose \(W\) has just one exceptional rim and at most two rims in total. Each rim uses a single hexagon in the Euclidean plane, so Lemma~\ref{lem:cubiccover} would give a \(3\)-flow. For \(W^+\) with just one rim of parameter divisible by three, the squared Euclidean length of its contribution at \(x\) is zero modulo three by the identity in that lemma. Indeed all spokes there have the same sign in the triple orientation. The extra unit edge would require squared length one.

\step{Prescribing a contribution.}
Orient the rim from the \(a\)-vertices to the \(b\)-vertices, with spokes from \(a_i\) to \(x\) and from \(y\) to \(b_i\). Fix a unit triple \(u+v+w=0\) in any normed plane. For a rim of parameter \(n\), choose \(h\) with \(0\le h\le n\) and \(n-h\) even. We claim that the rim can contribute
\begin{equation}\label{eq:contribution}
                   h u+\frac{n-h}{2}(v+w)=\frac{3h-n}{2}u
\end{equation}
at \(x\), with the opposite at \(y\).

Choose \(h\) pairs \(a_i,b_i\) and give both their spokes the label \(u\). On each remaining pair put \(u\) on \(a_i b_i\). Every cubic vertex sees \(u\) once. After splitting the hubs into leaves, the remaining edges form paths and even cycles. Alternate \(v,w\) on each. A path joining two leaves at \(x\) has even length, hence contributes one spoke of each label. There is an even number of paths with just one end at \(x\), since \(n-h\) spokes there remain. Choose their starting labels to give equal counts, proving \eqref{eq:contribution}. Each cubic vertex sees the triple once, and the two sets of cubic columns on the rim cancel.

For \(n=3d\), the choices \(h=d,d+2\) give zero and \(3u\), respectively. For \(n=3d+1\) take \(h=d+1\) to get \(u\). For \(n=3d+2\) take \(h=d\) to get \(-u\). Reversing all signs if needed makes either exceptional rim supply any prescribed unit vector.

\step{The remaining graphs.}
Every vector of norm at most two in a normed plane is a sum of two unit vectors. For a nonzero target \(z\), vary a unit vector \(v\) from \(z/\|z\|\) to its negative. The function \(\|z-v\|\) takes the value one along the way.

For \(W\) with one exceptional rim and at least two ordinary rims, give the exceptional rim contribution \(u\), and two ordinary rims contributions \(3v,3w\) with \(3(v+w)=-u\). Give all further rims zero contribution using a triple already chosen. The cubic columns span at most three dimensions and the hub columns are opposite. This gives rank at most four. Lemma~\ref{lem:cubiccover} excludes smaller Euclidean rank.

For \(W^+\) with only ordinary rims and \(s\ge2\), put \(u\) on \(x\to y\) and use two ordinary rims with \(3(v+w)=u\). Again give the other rims zero contribution with one of these two triples. Now the rank is at most three. Theorem~\ref{thm:two} excludes rank at most two in the Euclidean case.
\end{proof}

\begin{example}[Three ranks using only rims]
We can now compare all three ranks within these families.
For \(k\ge2\), the graphs \(\AW_{2(12k+1)}, W^+(3k,3k)\) and \(W(12k-11,3,3)\)
have ranks \(\infty,3,4\), respectively, and all have circular flow number
\(3+1/(4k)\). Indeed a rim of parameter \(n\) contributes either
\((\Delta,[a,b])=(n,[0,n])\) or \((-n,[-n,0])\), with contributions
adding across rims. For the two equal rims the larger denominator in
Theorem~\ref{thm:hub} is \(4k\), from equal signs. For the three rims
normalisation forces a positive sign on the first, contributing \(4k-4\)
to \(j-a\). Each remaining rim contributes at most two, attained together
with negative signs. The single rim is covered by Theorem~\ref{thm:wheel}.
\end{example}

\section{How far from unit length?}\label{sec:near}

There is a quantitative question behind the failure of the unit-flow condition in \cite[Conjecture 5.3]{Li}. If some edge lengths must change, how much do they have to change? For a normed plane \(Y\) write \(\phi_Y(G)\) for the least \(r\) for which a vector flow exists with every length in \([1,r-1]\). We set \(\phi_Y(G)=\infty\) when no such flow exists. The infimum is attained whenever it is finite, by compactness. Thus \(\phi_{\ell_p^2}=\phi_{2,p}\) in the notation of Li et al. We call a plane smooth if its unit circle is \(C^1\).

In the Euclidean case \(\phi_Y\) is the complex flow number. Mattiolo, Mazzuoccolo, Rajn\'ik and Tabarelli \cite{complex} computed it for ordinary wheels and used odd rims to bound it on cubic graphs. Our rim is even. Here the restriction comes from having to balance two hubs separately.

\begin{theorem}\label{thm:near}
For every smooth strictly convex normed plane \(Y\) there are constants \(c_Y,C_Y>0\) such that, whenever \(n\ge4\) and \(3\nmid n\),
\[
 \frac{c_Y}{n^2}\ \le\ \phi_Y(\AW_{2n})-2\ \le\ \frac{C_Y}{n^2}.
\]
In particular, for every fixed \(1<p<\infty\), along these wheels
\[
 \phi_{2,p}-2=\Theta_p\big((\phi_c-3)^2\big).
\]
\end{theorem}

The factor \(n^2\) has a geometric explanation. A small error in length allows a small change of direction at every step around the rim. After \(n\) steps the change in direction can be \(n\) times as large. The hub adds up the effects at \(n\) vertices, giving a second factor of \(n\). The upper bound will use both factors by varying a triple slowly along the rim.

Orient the rim from the \(a\)-vertices to the \(b\)-vertices and the spokes from \(a_i\) to \(x\) and from \(y\) to \(b_i\). List the rim values in cyclic order as \(z_1,\ldots,z_{2n}\), retaining their assigned directions. At each rim vertex the spoke value is the negative of the sum of its two incident rim values. Each hub sees every rim edge once in this sum. Consequently the problem is exactly to arrange
\begin{equation}\label{eq:near}
 \sum_{i=1}^{2n}z_i=0,\qquad
       \|z_i\|,\ \|z_i+z_{i+1}\|\in[1,1+\delta]
\end{equation}
with indices read cyclically, where the two bounds apply to both lengths and \(\delta=r-2\).

\subsection{Following a nearly equilateral triple}

Let \(\Gamma\) be the unit circle, with a choice of orientation in the plane. For \(u\in\Gamma\) let \(\tau u\) be the unique \(v\in\Gamma\) with \(\|u+v\|=1\) and \(\det(u,v)>0\), as in Section~\ref{sec:three}. Then
\[
                 u+\tau u+\tau^2u=0,\qquad \tau^3u=u .
\]
Indeed \(\det(u,v)=\det(v,w)=\det(w,u)\) whenever \(u+v+w=0\). Two nonparallel points of \(\Gamma\) have distinct tangent directions. Otherwise the parallel supporting lines, by strict convexity and central symmetry, touch at identical or opposite points.

We need two consequences of this observation. First, \(\tau\) and its square are \(C^1\) and Lipschitz on \(\Gamma\). Second, there is a constant \(K_0\) such that for all unit \(u,v\),
\begin{equation}\label{eq:stability}
   \min_{j=1,2}\|v-\tau^j u\|\le K_0\,\big|\|u+v\|-1\big|.
\end{equation}
To see both, consider \(\|u+v\|-1\) in local parameters on the two circles. At a zero its derivative in the second parameter is nonzero, since the tangents at \(v\) and \(u+v\) have different directions. The implicit function theorem gives the two smooth branches locally. The mean value theorem gives \eqref{eq:stability} near each branch, with a uniform constant by compactness. Away from them the right-hand absolute value has a positive minimum. The Lipschitz bounds follow from the same compact local charts.

\begin{proof}[Lower bound in Theorem~\ref{thm:near}]
Normalize \(u_i=z_i/\|z_i\|\). Then \(\|z_i-u_i\|\le\delta\), so
\(\big|\|u_i+u_{i+1}\|-1\big|\le3\delta\). Choose \(e_i\in\{1,2\}\) such that \(u_{i+1}\) is within \(3K_0\delta\) of \(\tau^{e_i}u_i\). Put \(j_1=0\) and \(j_{i+1}=j_i+e_i\) modulo three.

Iterating a Lipschitz estimate directly could multiply the error at every step. Instead compare \(\tau^{-j_i}u_i\) and \(\tau^{-j_{i+1}}u_{i+1}\). Their distance is at most \(3K_0 K_1\delta\), where \(K_1\) bounds the Lipschitz constants of the three powers of \(\tau\). Summing these distances and applying \(\tau^{j_i}\) once yields
\[
             \|z_i-\tau^{j_i}u_1\|
               \le \delta+3K_0K_1^2(i-1)\delta .
\]
The sum of the approximating vectors is
\((N_0-N_2)u_1+(N_1-N_2)\tau u_1\), where \(N_j\) counts the occurrences of exponent \(j\). Its coefficients cannot both vanish since \(3\nmid 2n\). Its norm is bounded below uniformly in \(u_1\), because the basis \((u,\tau u)\) varies continuously on a compact circle and is always independent. But the original vectors sum to zero. Summing the error bound now gives \(c\le C n^2\delta\) for positive constants depending only on \(Y\).
\end{proof}

\subsection{Spreading one missing vector along the rim}

\begin{proof}[Upper bound in Theorem~\ref{thm:near}]
Choose a unit triple \(a+b+c=0\). Write \(n=2L+K\), with \(K=L+1\) if \(n\equiv1\pmod3\) and \(K=L-1\) otherwise. Start with the cyclic list
\begin{equation}\label{eq:blocks}
                     (a,c)^L\quad (b,c)^L\quad (a,b)^K .
\end{equation}
Each entry and each consecutive sum is unit. Its total is \((L-K)c\), exactly one unit vector too many in one direction. We will adjust only the first two blocks.

For small real \(t\), choose unit vectors \(P(t),Q(t)\) with
\[
 P(0)=a+c,\qquad Q(0)=b+c,\qquad P(t)+Q(t)=(1+t)c .
\]
Also write \(P(t)=a(t)+c_1(t)\) and \(Q(t)=b(t)+c_2(t)\) as sums of unit vectors, with initial pairs \((a,c),(b,c)\). All these choices can be made \(C^1\) and hence locally Lipschitz. Indeed the addition map \(\Gamma\times\Gamma\to Y\) has invertible derivative at each of the three initial pairs, by independence of the two tangents. Apply its local inverse first at \((a+c,b+c)\), then at the two other pairs.

Set \(m_j=\min\{j,L+1-j\}\), \(S=\sum_{j=1}^L m_j\), and
\[
                   t_j=(K-L)m_j/S\qquad(1\le j\le L).
\]
The sum of the \(t_j\) is \(K-L\). Their maximum absolute value is \(O(1/L)\), so the choices just made are valid for large \(L\). Adjacent parameters differ by at most \(1/S\), as do the end parameters from zero, and \(S\ge L^2/4\).

Replace pair \(j\) in the first block by \((a(t_j),c_1(t_j))\) and pair \(j\) in the second by \((b(t_j),c_2(t_j))\). The total is now exactly
\[
                \sum_{j=1}^L\big(P(t_j)+Q(t_j)\big)-Kc=0 .
\]
Within a pair, the sum is still unit. Between consecutive pairs in the same block, changing one parameter to its neighbour changes a unit sum by \(O_Y(1/S)\). At block boundaries both parameters are within \(1/S\) of zero, where the sums in \eqref{eq:blocks} are unit. Thus all lengths lie between \(1-\eta\) and \(1+\eta\) for \(\eta=O_Y(L^{-2})\). Rescale by \(1/(1-\eta)\) to obtain \eqref{eq:near} with \(\delta=O_Y(n^{-2})\). The finitely many smaller wheels have finite index by placing a scalar flow on a line, so enlarging the constant covers them as well.
\end{proof}

\begin{corollary}[Explicit Euclidean bounds]\label{cor:euclidean}
For \(n\ge4\) with \(3\nmid n\) we have
\[
 \frac{1}{5n^2+2n}\le \phi_{2,2}(\AW_{2n})-2\le\frac{400}{n^2}.
\]
\end{corollary}
\begin{proof}
For the lower bound assume \(\delta\le1/6\), since larger values already suffice. The sum of adjacent normalized vectors has length within \(3\delta\) of one. On the resulting interval the function \(s\mapsto2\arccos(s/2)\) has derivative of absolute value at most \(4/\sqrt7\). The angle between these vectors therefore differs from \(2\pi/3\) by at most \(5\delta\). Approximate each normalized vector by one of the three rotations of the first vector through multiples of \(2\pi/3\), following a shortest path around the rim. At distance \(j\) the error is at most \(5j\delta\). The distances sum to \(n^2\), and normalization costs at most \(2n\delta\). The approximating sum has squared length \(a^2-ab+b^2\) for integers \(a,b\) not both zero, so its length is at least one.

For the upper bound, use \(c=1,\ a=\exp(2\pi i/3),\ b=\overline a\). In the first two blocks rotate the pairs through opposite angles \(\theta(t)\) and \(-\theta(t)\), where
\[
                    \theta(t)=\arccos((1+t)/2)-\pi/3 .
\]
Their four entries sum to \(2\cos(\pi/3+\theta(t))=1+t\). For \(L\ge3\) the parameters satisfy \(|t_j|\le1/2\), where \(|\theta'|\le1\). The angle jump at a join is at most \(2/S\), hence \(\eta\le2/S\) in the preceding proof. Thus \(\delta\le4/(S-2)\le32/L^2\le400/n^2\). When \(L<3\), the scalar bound \(\phi_c\le4\) suffices.
\end{proof}

\section{When an odd cyclic cover helps}\label{sec:covers}

The graph \(\AW_{14}\) has circular flow number \(7/2\). Passing to a three-sheeted cyclic cover cannot give it a \(3\)-flow. Neither can passing to five sheets. Seven sheets suffice. We will see why the answer depends on the number of spokes at one hub and on the prime factors of the cover degree.

An \(\ell\)-fold cyclic cover has vertices \((v,i)\) with \(i\in\Z/\ell\Z\). Each base edge \(uv\), given a reference direction from \(u\) to \(v\), lifts to the edges
\((u,i)(v,i+c_{uv})\) for a chosen shift \(c_{uv}\). As in \cite{LM}, the cover may be disconnected. We ask whether \emph{some} assignment of shifts gives a cover admitting a nowhere-zero \(3\)-flow. Call such a degree \emph{admissible} for \(G\), with degree one referring to \(G\) itself.

Luo, Ma, Stephens and Ye \cite[Problem~4.1]{LM} ask which bridgeless graphs admit such a cover for a fixed odd degree \(\ell\ge3\). They settle degree three on these wheels and exclude all odd degrees for \(\AW_8\) \cite[Theorem~4.3 and Proposition~4.4]{LM}. We give a reduction for a class with arbitrarily many hubs and an arithmetic criterion under a hypothesis on the degree.

\subsection{One sign per sheet}

Suppose a connected graph \(G\) consists of a nonempty connected bipartite graph \(C\) with parts \(A,B\), and an independent set of hubs. Every vertex of \(C\) has degree three in \(G\). A spoke \(e\) has sign \(\sigma_e=1\) if its endpoint in \(C\) lies in \(A\), and \(-1\) otherwise. The two sides of the bipartition may both send spokes to the same hub.

\begin{lemma}\label{lem:word}
The degree \(\ell\) is admissible if and only if there is a word \(S\in\{1,-1\}^{\Z/\ell\Z}\) and a shift \(c_e\) for each spoke such that at each hub \(v\)
\begin{equation}\label{eq:word}
            \sum_{e\ni v}\sigma_e S(i-c_e)=0
           \quad\text{in }\F_3\quad\text{for every }i\in\Z/\ell\Z .
\end{equation}
\end{lemma}
\begin{proof}
Relabel the sheets by a translation at each vertex of \(C\), making all shifts on a spanning tree of \(C\) zero. This is possible recursively from a root. In a modulo-three orientation every lifted cubic vertex is a source or a sink. Along the tree, the choice at one vertex forces all the others. In sheet \(i\) let \(S(i)=1\) when the vertices of \(A\) are sources and \(-1\) when they are sinks, using the opposite convention on \(B\). Take spoke shifts from \(C\) to the hubs. The inflows at the lifted hubs are precisely \eqref{eq:word}. Conversely give every edge inside \(C\) shift zero, orient each copy according to \(S(i)\), and use the specified spoke shifts. All vertices are balanced modulo three.
\end{proof}

\begin{theorem}[Removing powers of three]\label{thm:remove}
For the graphs of Lemma~\ref{lem:word}, write \(\ell=3^a m\) with \(3\nmid m\). Then \(\ell\) is admissible if and only if \(m\) is admissible. In particular a cyclic cover of degree a power of three can have a \(3\)-flow only if the base graph does.
\end{theorem}

\begin{proof}
A solution of period \(m\) repeats to length \(\ell\). In the other direction use the Chinese remainder theorem to index sheets by \((i,j)\in\Z/3^a\Z\times\Z/m\Z\). Write each shift as \((b_e,d_e)\). Work over an algebraic closure of \(\F_3\). For any \(m\)-th root of unity \(\xi\), take the transform in the second coordinate
\[
                  S_\xi(i)=\sum_{j=0}^{m-1} S(i,j)\xi^j .
\]
If \(T\) denotes translation by one in the first coordinate, with \((Tg)(i)=g(i-1)\), the transformed hub equation is
\[
        \left(\sum_{e\ni v}\sigma_e\xi^{d_e}T^{b_e}\right) S_\xi=0 .
\]
Since \((T-I)^{3^a}=0\), a polynomial in \(T\) is invertible whenever its value at one is nonzero. Indeed it is a nonzero scalar times the identity plus a nilpotent operator. Hence whenever \(S_\xi\ne0\), every hub satisfies
\(\sum_{e\ni v}\sigma_e\xi^{d_e}=0\).

Fix \emph{any} \(i\) and retain the slice \(j\mapsto S(i,j)\). The preceding equality says its hub equations with shifts \(d_e\) hold at every frequency at which its transform is nonzero. Elsewhere they hold automatically. The \(m\) roots are distinct because \(3\nmid m\), so the transform is invertible. This slice solves \eqref{eq:word} at degree \(m\).
\end{proof}

\subsection{An arithmetic criterion}

Now suppose each hub receives its spokes from just one part of \(C\), possibly different parts for different hubs. Call its degree \(n_v\). In particular both hubs of \(\AW_{2n}\) have \(n_v=n\).

\begin{theorem}\label{thm:arithmetic}
Suppose \(G\) satisfies the preceding one-part condition at every hub. Let \(\ell=3^a m\) be odd, \(m>1\), \(3\nmid m\), and suppose the units modulo \(m\) are generated by \(3\) and \(-1\). Then \(\ell\) is admissible if and only if, for every hub \(v\),
\begin{equation}\label{eq:coins}
               n_v=3k_v+\sum_{\substack{p\mid m\\p\ {\rm prime}}} p\,t_{v,p}
             \qquad(k_v,t_{v,p}\in\Z_{\ge0}).
\end{equation}
Sufficiency holds without the generation hypothesis.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:remove} we can work at degree \(m\).

\step{A word for all the hubs.}
For each prime \(p\mid m\), choose a sign word \(S_p\) of length \(p\) whose sum is zero modulo three. For example take \((p+3)/2\) plus signs. Use
\[
                        S(i)=\prod_{p\mid m,\ p\ {\rm prime}} S_p(i\bmod p).
\]
Three copies of any shift sum to zero. For a group of \(p\) spokes use shifts that run through all residues modulo \(p\) and are zero modulo every other prime divisor of \(m\). The Chinese remainder theorem supplies them, and their translates of \(S\) sum to zero at each position. Apply the decomposition \eqref{eq:coins} separately at each hub.

\step{Why a pair of opposite frequencies matters.}
For necessity, let \(S\) solve \eqref{eq:word} and write
\[
        \widehat S(\xi)=\sum_i S(i)\xi^i,\qquad
        M_v(X)=\sum_{e\ni v} X^{c_e}
\]
using nonnegative representatives of shifts. The common sign at a hub drops out. For every \(m\)-th root \(\xi\), \(M_v(\xi)\widehat S(\xi)=0\) in characteristic three. Since \(S(i)^2=1\), orthogonality gives
\[
             \sum_{\xi^m=1}\widehat S(\xi)\widehat S(\xi^{-1})
                   =m\sum_i S(i)^2=m^2\ne0 .
\]
Thus there is one \(\xi\) for which both factors are nonzero. Put \(d=\operatorname{ord}(\xi)\). If \(d=1\), all hub degrees are multiples of three. Otherwise \(M_v\) vanishes at \(\xi,\xi^{-1}\), and hence at all their powers by \(3^j\) by Frobenius. Reduction from units modulo \(m\) onto units modulo \(d\) is surjective by the Chinese remainder theorem. Our hypothesis therefore gives vanishing at every primitive \(d\)-th root.

\step{Counting the shifts.}
Group the shifts of a fixed hub by residue modulo \(d\), then reduce the counts modulo three to \(0,1,2\). Their ordinary sum \(N\) differs from \(n_v\) by a nonnegative multiple of three. There are at most two distinct prime divisors of \(d\). Indeed, taking square classes of the units modulo each odd prime gives an elementary abelian quotient of rank equal to the number of distinct primes, generated here by at most two elements.

If \(d=p^b\), the reduced count polynomial of degree below \(d\) is divisible over \(\F_3\) by
\[
                   \Phi_{p^b}(X)=\sum_{j=0}^{p-1} X^{jp^{b-1}} .
\]
Its quotient has degree below \(p^{b-1}\), so the counts are constant in each block of \(p\) positions equal modulo \(p^{b-1}\). Hence \(N\) is a multiple of \(p\).

Let \(d=p^b q^c\), \(p<q\) prime. If \(N\ge 2p\), one of \(0,p,2p\) has the same residue as \(N\) modulo three and is at most \(N\). Assume \(N<2p\). View the counts as a rectangular array on \(\Z/p^b\Z\times\Z/q^c\Z\). Partition it into \(p\)-by-\(q\) blocks by fixing the two coordinates modulo \(p^{b-1},q^{c-1}\), respectively. Within each block the entries over \(\F_3\) have the form
\[
                              A_{ij}=\alpha_i+\beta_j .
\]
To verify this, expand the array in characters over the algebraic closure. The coefficients with both coordinate characters of full order vanish by the primitive-root condition. Every remaining character is constant on a block in at least one coordinate. Thus each rectangular mixed difference vanishes, giving the asserted form by taking the first row and column.

If both lists vary, take two unequal rows. They differ in all \(q\) columns, hence have at least \(q\) nonzero entries between them. Each of the remaining \(p-2\) rows has at least one nonzero entry. This gives \(N\ge q+p-2\ge2p\), a contradiction. Thus in each block the counts are constant along one coordinate. The ordinary block sum is a multiple of \(p\) or \(q\), as required.
\end{proof}

\subsection{Thirteen sheets}

The generation hypothesis matters even for prime degrees. The group of units
modulo thirteen has order twelve, while \(3,-1\) generate a subgroup
of order six. We can still give an exact answer, with a different set
of allowed hub degrees.

\begin{proposition}\label{prop:thirteen}
Let \(G\) have the connected bipartite core and independent hubs of
Lemma~\ref{lem:word}. Suppose each hub receives spokes from just one
part of the core. Then degree thirteen is admissible if and only if
each hub degree is divisible by three or is at least ten.
\end{proposition}
\begin{proof}
Index the sheets from zero. Put \(S(i)=-1\) on \(\{0,1,2,3,5\}\)
and \(S(i)=1\) elsewhere. For ten spokes take the shifts
\[
                   (0,0,1,1,2,4,4,6,7,9).
\]
The sum of these translates is six at positions \(0,8,10,11,12\) and
zero elsewhere. Thus it vanishes modulo three.
Interchanging multiplicities one and two gives eleven shifts and
negates the sum modulo three. Triples of identical shifts can always
be added, so this one word works for all the indicated degrees.

For necessity, suppose some hub degree is nonzero modulo three. Use a
solution \(S\) of \eqref{eq:word} and a primitive thirteenth root
\(\zeta\) in \(\F_{27}\). Write
\[
               S(i)=\sum_{j\bmod13} a_j\zeta^{ij}.
\]
Then \(a_0=0\) by the equation at that hub, and \(a_{3j}=a_j^3\)
by Frobenius. The twelve nonzero indices form four orbits of size three
under multiplication by three. The constant term of \(S^2=1\) shows
that the support contains two opposite orbits.

If these were the whole support, rescale the frequency indices so that
the orbits are \(\pm\{1,3,9\}\). Put \(a=a_1,\ b=a_{-1}\). Frequency two
in \(S^2\) gives \(a^2+2ba^3=0\), so \(ab=1\). But then its constant
term would be \(2(ab+(ab)^3+(ab)^9)=0\) in characteristic three.
Hence at least three orbits occur.

For each hub let \(C(i)\) count its shifts equal to \(i\), reduced to
\(0,1,2\). The convolution \(C*S\) vanishes. Thus the Fourier expansion
of \(C\) has at most one nonconstant orbit. If \(C\) is constant and nonzero the hub already has at least
thirteen spokes. If \(C\) is identically zero its degree is divisible
by three. In every other case
\[
 C(i)=\lambda+T(i),\qquad
 T(i)=\operatorname{Tr}_{\F_{27}/\F_3}(c\zeta^{ri}),
 \qquad c\ne0,\quad r\ne0\bmod13.
\]
Indeed the three coefficients in an orbit are successive cubes.
The elements \(c\zeta^{ri}\) represent the thirteen pairs \(\{z,-z\}\)
in \(\F_{27}^{*}\), one from each. The trace is a nonzero linear functional (its polynomial \(x+x^3+x^9\) cannot vanish on the whole field). Its kernel has nine elements,
so \(T\) vanishes four times. Both nonzero values occur. Otherwise
\(T^2=\pm T\), impossible since \(\{1,3,9\}\) is disjoint from its
sumset \(\{2,4,5,6,10,12\}\) modulo thirteen. Since \(\sum_i T(i)=0\) in \(\F_3\), the
other nine positions split into three and six. Translation by \(\lambda\)
permutes the three multiplicities \(3,4,6\). The ordinary sum of the
reduced counts is therefore at least \(4+2\cdot3=10\). This proves
the necessity at every hub of degree not divisible by three.
\end{proof}

In particular, thirteen is admissible for \(\AW_{20}\) although
\(10\notin3\Z_{\ge0}+13\Z_{\ge0}\). Thus \eqref{eq:coins} can fail
as a necessary condition.

\subsection{The first odd degree for a wheel}

\begin{corollary}[First odd degree]\label{cor:least}
For \(n\ge3\) the least admissible odd degree \(\ell>1\) of \(\AW_{2n}\) is
\[
\begin{array}{c|cccc}
 \text{condition} &3\mid n& n=4& n=7&
       3\nmid n,\ n\notin\{4,7\}\\ \hline
 \text{least degree}&3&\text{none}&7&5 .
\end{array}
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:remove} deals with degree three. At degree five, Theorem~\ref{thm:arithmetic} gives exactly the integers \(3k+5t\), which among integers at least three omit only \(4,7\). Seven sheets work for seven spokes by the word construction.

The exclusion for four spokes is \cite[Proposition~4.4]{LM}.
\end{proof}

For example, \(\AW_{10}\) has a \(3\)-flow on a five-sheeted cyclic cover. Put the sign word \((+,+,+,+,-)\) on the five copies of the rim and use each shift once at each hub. Every lift of a hub sees a signed total of \(3\) or \(-3\). The base graph itself has circular flow number \(10/3\) and admits no unit flow in a strictly convex plane, by the single-hexagon argument of Section~\ref{sec:three}. The extra sheets allow the choices of source and sink to vary from one copy of the rim to the next.

\appendix

\section{The Euclidean case at rank four}
\label{sec:four}

\begin{theorem}\label{thm:four}
A Euclidean unit-vector flow of balance rank at most four implies a nowhere-zero
$4$-flow, in every ambient dimension.
\end{theorem}

The new difficulty is that the parity argument in Section~\ref{sec:threegeneral} may leave four independent residues. We keep a three-edge cut in view throughout. Its three labels form an equilateral triangle, and rational combinations of those three labels have a useful reduction modulo two. The proof sorts the three cut rows by their residues. If they agree, the averaging argument already does most of the work. If they differ, we will also vary the proportions in which we mix two rows.

The three cases are treated in Sections~\ref{app:equal}, \ref{app:distinct}
and~\ref{app:two}. We use Theorem~\ref{thm:threegen} and
Lemmas~\ref{lem:parity} and~\ref{lem:small} throughout.

\subsection{The rows at a fixed cut}
Suppose that $G$ has a unit flow $f$ with $r(f)=4$ and has no $4$-flow.
As before, leave each class of zero divergence unselected. Split each other class $i$ into $\gcd_v|h_i(v)|$ directed parts of equal
primitive divergence. Call these parts layers. A layer keeps its original unit
label $u_i$. Layers with parallel labels come from the same class and have
identical divergence. A row below is the integral divergence of a layer, and its
\emph{residue} is its reduction modulo two. There are at least six active labels,
since the columns of $H$ have rank four and lie in the space of relations
among the active labels, of codimension at least two.

Let $s$ be the sum of the residues, counting layers with multiplicity. Any
selection summing to $s$ has even complement and so contains an odd cut.
We call this a witness for the selection. On its shore, every unselected row
sums to zero. The selected row sums give a relation on their labels and add
to an odd integer. In particular $s$ cannot be a sum of at most two residues.
For a selection of three distinct residues giving $s$, every coefficient in
the witness is nonzero. Hence none of those layers can have an identical
unselected copy.

Fix a $3$-cut $T$ and one shore, also denoted by $T$. Write $h(T)$ for the
sum of a row $h$ on that shore. Three unit vectors summing to zero are
pairwise nonparallel, so the cut uses three different classes, each with
gcd one. Normalize their labels $x_i$ and rows $a_i$ so that
\[
 x_1+x_2+x_3=0,\qquad a_i(T)=1\quad(1\le i\le 3).
\]
Let $L$ be the lattice of integer vectors in the real row space of $H$.
It has rank four and $L/2L$ embeds in $\F_2^{V(G)}$, since an even vector
in $L$ can be halved in $L$. In this four-dimensional space define
\[
 W=\{z:z(T)=0\},\qquad \overline a_i=s+d_i,\qquad d_i\in W.
\]
Here a bar denotes a residue. Each $d_i$ is nonzero.
The remaining layers, called outside layers, have residues in
$W\setminus\{0,d_1,d_2,d_3\}$, since otherwise $s$ would be a sum of at
most two residues. Their sum is $d_1+d_2+d_3$. The outside rows span a
three-dimensional real space. Indeed, modulo their span, the identity
$\sum_i u_i h_i=0$ and independence of $x_1,x_2$ give $a_1=a_2=a_3$.
Also, $T$ annihilates all outside rows. Thus there are at least three
outside layers.

Put $U=\mathbb Q x_1+\mathbb Q x_2$. Every unit vector in $U$ has the form
$(b x_1+c x_2)/e$ with relatively prime integers $b,c,e$ and
$b^2-bc+c^2=e^2$. Reduction modulo two shows that $e$ is odd and
$(b,c)$ is nonzero modulo two. In particular we can map every such unit vector to $(b,c)\bmod 2$ by reducing its rational coordinates. This map is additive on the subgroup with odd coordinate denominators. We use two consequences.
\begin{itemize}
\item no integer relation on unit vectors in $U$ has exactly one odd coefficient,
\item if all active labels belong to $U$, reduction gives a nowhere-zero
$\F_2^2$-flow. Any omitted class of zero divergence can receive a constant
nonzero value.
\end{itemize}
In arguments about the labels all spans and quotients below are over $\Q$ unless specified otherwise. If there are exactly six active labels,
the space of rational relations has dimension at least four, hence all labels
lie in $U$, which is impossible.

If $d_i=d_j$ for $i\ne j$, two outside residues cannot sum to $d_i$.
Otherwise take the two three-layer selections obtained by adding $i$ or
$j$ to those same layers. The two witnesses put $x_i$ and $x_j$ in the
same rational span of two outside labels. That span must be $U$.
The chosen triangle row has even cut sum because the other row with that
residue is unselected. The other two coefficients have opposite parity,
a contradiction.

\subsection{A rounding observation}
For an integral row $g$, a fractional selection of oriented edges in the
unit box with divergence $g$ can be rounded to a subset with the same
divergence, by incidence-matrix integrality. Negative coefficients on whole
layers are handled by reversing those layers first. The vector equation on
a witness will always use the original directions and original rows.

\begin{lemma}\label{lem:fourmix}
Let $B,C$ be rows of two disjoint directed sets with the same nonzero
residue $z$. Suppose that for $D=2^t$, $t\ge1$, and $c$ odd we have
\[
                 B-cC\equiv D w\pmod{2D},
\]
where $w$ is a binary vector, interpreted via any integral representative.
For every positive odd $n<D$ one can select a subset of their union with
divergence $g_n$ of residue $z+w$. On any cut meeting their union only
in that subset the original cut sums obey
\[
           (D-n)B(X)+r_n C(X)=0,\qquad
 -D<r_n<D,\qquad r_n\equiv nc\pmod{2D}.
\]
If $r_n=ns+(D-n)t'$ for fixed rational numbers $s,t'$ and every such $n$,
then $s+t'=\pm1$. For $D\ge4$ one has
$(s,t')\in\{(\pm1,0),(0,\pm1)\}$. If $r_n/(D-n)$ is constant it is $\pm1$,
also for $D=2$.
\end{lemma}

\begin{proof}
Choose the odd integer $\ell\in(-D,D)$ with $\ell\equiv D-nc\pmod{2D}$.
Then $g_n=(nB+\ell C)/D$ is integral with the stated residue, and rounding
gives the subset. If it contains all crossing edges of the two sets, then
$g_n(X)=B(X)+\operatorname{sgn}(\ell) C(X)$. This gives the formula with
$r_n=\operatorname{sgn}(\ell)D-\ell$. For $n$ and $D-n$, the two $r$-values
sum to $D$ or $-D$. In the affine case their sum is fixed, so all have the
same sign and $s+t'=\pm1$. They are distinct because $c$ is odd. They
therefore run through the positive odd integers below $D$ or their negatives.
An affine permutation of that progression preserves or reverses order,
giving the assertions, including the constant-ratio case.
\end{proof}

\step{Choosing the modulus.} Work in the saturated rank-three lattice
$L_0=\{h\in L:h(T)=0\}$, whose reduction is $W$ (subtract $h(T)a_1$ from any lift $h$ of an element of $W$).
Consider rows with the same nonzero residue $z$ in this lattice, including
a primitive row, and spanning at least two dimensions. Extend that primitive
row to an integral basis. The other basis vectors may have any prescribed
residues completing $z$ to a binary basis, by elementary column operations.
The first coordinate of every row is odd, the other two even. Take $D=2^t$
to be the largest power of two dividing all the latter coordinates.
Divide those coordinate pairs by $D$ and reduce modulo two. This assigns
a mark in $W/\langle z\rangle$ to each row. At least two marks differ
since the first basis row has mark zero and maximality of $D$ forces a nonzero mark. For any two rows $B,C$ and either
representative $w$ of their mark difference, choose $c$ to match the first
coordinate in $B-cC\equiv D w\pmod{2D}$. It is odd and the other two
coordinates agree automatically. Thus Lemma~\ref{lem:fourmix} applies.

\subsection{Three equal residues}\label{app:equal}
Write $d_i=a$. Outside residues avoid $a$ and never sum to $a$ in pairs.
The distinct outside types inject into the three nonzero points modulo $a$. Since their sum is
$a$, there must be three independent types $P,Q,R$, each of odd multiplicity.

If $a_1=a_2=a_3$ as integral rows, the three classes by themselves give a
modulo-three orientation and the outside layers independently give a unit flow
of rank three. Combining the two $4$-flows gives the result. Otherwise choose
the largest $t$ for which $a_1,a_2,a_3$ agree modulo $2^t$ and put
$w_{ij}=(a_i-a_j)/2^t\bmod 2\in W$. For nonzero $w_{ij}$ the three-class
averaging in the rank-three proof gives a duplicate of residue
$s+a+w_{ij}$. Explicitly, start with two copies of $d=(a_i+a_j)/2$ and
$e=a_k$ for the remaining index $k$, and replace $(d,d,e)$ by
$((d+e)/2,(d+e)/2,d)$ a further $t-1$ times. The successive differences
halve up to sign. Selecting one final duplicate and only outside layers besides
it forces $a_i(X)+a_j(X)=a_k(X)=0$ on a witness, by invertibility on the
two distinct row values.

In the basis $P,Q,R$, weight three for $w_{ij}$ would require only the
duplicate, whose cut sum is zero. Weight two would require one additional
unit label parallel to $x_i-x_j$ with rational ratio. This is impossible
since $\|x_i-x_j\|=\sqrt 3$.
Thus all nonzero differences have weight one. Since $w_{12}+w_{23}+w_{31}=0$, two are equal, say to $P$, and the third is zero.
Choose any one layer of each of types $Q,R$ to accompany the duplicate.
The two resulting witnesses put two independent differences $x_i-x_j$ in
the span of those labels, since a zero coefficient of the difference would force
all remaining cut sums zero. All labels of types $Q,R$ therefore lie in $U$.
If type $P$ occurs once, the vector identity at a nonzero entry of its row
puts its label in $U$ too. All active labels then reduce modulo two,
giving the forbidden $4$-flow.

If $P$ occurs more than once, choose one layer of each of the four types
$s+a,P,Q,R$. In a witness the first two coefficients are even because
each has an unselected row of the same residue. The last two coefficients
have opposite parity. If the coefficient of the $P$-label is nonzero,
the relation puts that label in $U$. If it vanishes, discard the term.
In either event we have a relation in $U$ with just one odd coefficient,
which is impossible.

\subsection{Three distinct residues}\label{app:distinct}
Write $M$ for the number of outside layers. Whenever two of their residues
sum to $d_i$, they and class $i$ give a witness with three nonzero coefficients.
Form a graph on the outside layers joining such pairs. If it is connected,
the witnesses for a spanning tree together with the original triangle are
independent in the column space of the layer matrix. Peel off one leaf at a
time to see this. Thus $M\le4$. Since each layer in the tree has no identical
copy, $M=3$ would give six active labels and has already been excluded.

If $d_1+d_2+d_3=0$, the available residues form an affine plane
$\{z,z+d_1,z+d_2,z+d_3\}$ and their four multiplicities have the same parity.
Every pair of different types is joined. If at least two types occur we have
$M=4$. Two types of multiplicity two would make every tree witness use the
same $i$. The other two triangle rows would agree on all four basis columns,
contrary to their distinct residues. If all four occur, denote their labels
by $y_0,y_1,y_2,y_3$ in the displayed order. We have
$y_i=b_i y_0+c_i x_i$ with nonzero rational coefficients. If $y_0\in U$
all labels are in $U$. Otherwise, for every pair $i,j$ the fact that
$x_k=-x_i-x_j$ belongs to the span of $y_i,y_j$ forces
$c_i/b_i=-c_j/b_j$. This is impossible for all three pairs.

Now suppose $d_1,d_2,d_3$ are independent. Put $z=d_1+d_2+d_3$. The
available residues are again $z,z+d_1,z+d_2,z+d_3$. The first has odd
multiplicity and the other three have the same parity. As soon as another
type occurs the graph is connected through type $z$, so $M=4$ and all
four types occur once. Denote the corresponding rows by $B_0,B_1,B_2,B_3$
and their labels by $y_0,y_1,y_2,y_3$. In the witness on $a_i,B_i,B_0$
write the cut sums as $b_i,c_i,e_i$, respectively. The $B_i$ for $i>0$
have residues summing to zero, and the $a_i-B_i$ have identical residues.
Hence $b_i,c_i$ are even, $e_i$ odd. The four basis columns imply
\[
 B_0=\sum_{i=1}^3(e_i/c_i) B_i,\qquad
 a_i-a_j=(b_i/c_i)B_i-(b_j/c_j)B_j .
\]
Let $\nu_2$ denote exponent of two in a nonzero rational number.
Since any two of the three residues $\overline B_i$ are independent, clearing
powers of two and reducing the first equation shows the least valuation
among $e_i/c_i$ must occur three times. Thus all $\nu_2(c_i)=k\ge1$.
Likewise the second equation, whose left side has residue
$\overline B_i+\overline B_j$, gives $\nu_2(b_i)=k$ for each $i$.
But then the three rational numbers
\[
             \langle x_i,y_0\rangle
             =\frac{c_i^2-b_i^2-e_i^2}{2b_i e_i}
\]
all have valuation $-1-k$. After multiplication by $2^{k+1}$ all three are odd modulo two, so
their sum cannot be zero, contrary to
$x_1+x_2+x_3=0$.

It remains to treat just one outside type $z$. In both cases the $d_i$
represent the three nonzero elements modulo $z$. Mark the outside rows as
above. If two marks differ, choose the matching $d_i$ and apply
Lemma~\ref{lem:fourmix} with $w=z+d_i$ to those rows. Select the resulting
subset and class $i$. For each odd $n$, the two original cut counts on the
mixed layers are nonzero, since their linear relation in the lemma and the vector
identity would otherwise make all counts zero. This also excludes a copied
layer, by choosing it in a pair of different marks. Modulo $x_i$ the two
labels have a unique ratio in the relation. Thus $r_n/(D-n)$ is constant,
equal to $\pm1$. It follows that their sum or difference is parallel to $x_i$.
For distinct unit labels this says their unoriented lines are exchanged by
the Euclidean reflection normal to $x_i$. Indeed, after a sign change we
can write $u-v=\lambda x_i$. Since $\|u\|=\|v\|=1$, we have
$\lambda=2\langle u,x_i\rangle$. Two equal marks are now impossible,
since comparison with a third, different mark gives identical lines. Hence
$M\le4$ and $M=3$ is excluded. With all four marks, each label line is
sent to each of the other three by the three reflections. This would give
an orbit of size four under the group of order six generated by the three
triangle reflections, a contradiction.

\subsection{Exactly two equal residues}\label{app:two}
Write $d_1=d_2=a$, $d_3=b$ and $R=a+b$.
Outside residues avoid $a,b$ and cannot sum to $a$ in pairs.
Besides $R$, at most two can occur in the other coset of
$\langle a,b\rangle$. Since the outside sum is $b$, there must be two such
types $P,Q$ with $P+Q=b$, each of odd multiplicity, and $R$ has even
multiplicity. In particular $P,Q,R$ are independent.

The witnesses for all $P,Q$ pairs with class $3$ show as above that
the total number of these two types is at most four. If it is four,
the three tree witnesses and $T$ span, so $a_1=a_2$ and no $R$ layer
can occur. Say there are three layers of type $P$ and one of type $Q$,
with label $y_Q$. The three $P$ rows are independent by their individual
witnesses, so we can mark them as in Lemma~\ref{lem:fourmix}. For a pair
of different marks, the possible differences modulo $P$ are
$Q,R,Q+R$. In each case use the lemma with $z=P$ and $w$ the indicated
difference.
\begin{itemize}
\item For $Q$, select the rounded subset and class $3$. As in the one-type
case, the two label lines are exchanged by reflection normal to $x_3$.
\item For $Q+R$, select the subset and class $1$. Its cut count is zero
because $a_1=a_2$ and class $2$ is unselected. The two other labels are
independent, an impossibility.
\item For $R$, select the subset and classes $1,Q$. Again the count on
class $1$ is zero, so now the reflection is normal to $y_Q$.
\end{itemize}
One difference is forbidden, so two of the three marks are equal and both
differ from the third. Their label lines must coincide, impossible.

\step{The remaining configuration.}
There is now one layer each of types $P,Q$. Use $p,q$ for their rows
and $y_P,y_Q$ for their labels. At least two $R$ layers are necessary since
there are at least six active labels. A witness $T'$ for $3,P,Q$ gives
\[
 \gamma x_3+\delta y_P+\epsilon y_Q=0.
\]
The coefficient $\gamma$ is even, because
$\overline a_3=\overline a_1+R$. Interchange $P,Q$ so $\delta$ is odd
and $\epsilon$ even. Neither of $y_P,y_Q$ is in $U$, since either one
would put both in $U$ and give one odd coefficient. Therefore $x_1,x_2$
remain independent in the rational quotient by either outside label.

For each $R$ layer select it together with $1,P,Q$. Its coefficient
in a witness must be nonzero. Otherwise the witness would give a nonzero relation on $x_1,y_P,y_Q$, and by pairwise independence $x_1$ is in the span of
$y_P,y_Q$, which already contains $x_3$, a contradiction.
These witnesses, $T$ and $T'$ are independent, so there are exactly
two $R$ layers with rows $B_1,B_2$ and labels $z_1,z_2$.
In particular neither is a copy of the other.

Mark the four rows
\[
        W_i=a_3-a_i \quad (i=1,2),\qquad B_1,\ B_2
\]
of common residue $R$. They span the outside space because $B_1,B_2$
are independent by the preceding witnesses, and $T'$ kills them but
takes value $\gamma\ne0$ on both $W_i$. Use $B_1$ as the first
basis element of $L_0$, and lift $P,Q$ for the other two elements.
Denote the mark differences between $W_i$ and $B_j$ by
$w_{ij}\in\langle P,Q\rangle$. All their $P$-coordinates are identical.
In fact the transverse coordinates of every row are divisible by $D$.
Evaluating the congruence
\[
             W_i-cB_j\equiv D w_{ij}\pmod{2D}
\]
on $T'$ shows that the $P$-coordinate is $\gamma/D$ modulo two.
Here and below $w_{ij}$ is lifted by means of $p,q$.

\step{A mixed selection with positive triangle coefficients.}
For nonzero $w_{ij}$ and every odd $0<n<D$ use
$\ell,r_n$ from Lemma~\ref{lem:fourmix} for this congruence.
Round the integral row
\[
      g_n=a_i+\frac{nW_i+\ell B_j}{D}
           =\frac{(D-n)a_i+n a_3+\ell B_j}{D}.
\]
The congruence uses the signed difference $W_i$. The expanded expression permits rounding on three disjoint original layers, with the first two coefficients positive. The residue of $g_n$ is
$\overline a_3+w_{ij}$. Select the rounded set and any of $P,Q$ needed
to reach $s$. The added residues sum to $P+Q+w_{ij}$, so at most
one layer is added. On the witness shore $X$ the original cut sums satisfy
\begin{equation}\label{eq:fourwitness}
      n a_i(X)+(D-n)a_3(X)+r_n B_j(X)=0 .
\end{equation}
This follows by equating $g_n(X)$ to the full signed crossing sum.
If $B_j(X)=0$, independence of $x_i,x_3$ modulo the extra label
forces all crossing sums zero. Thus $B_j(X)\ne0$.

Use brackets for projection modulo the rational span of the extra
label, or the identity when no layer is added. Dividing the original vector equation by $-B_j(X)$ gives coefficients
$u=-a_i(X)/B_j(X)$ and $v=-a_3(X)/B_j(X)$. By \eqref{eq:fourwitness},
\[
       [z_j]=u[x_i]+v[x_3],\qquad nu+(D-n)v=r_n.
\]
The classes $[x_i],[x_3]$ are independent, so the coefficients are
unique and do not depend on $n$. For $D=2$ the sign of $u+v$ is exactly $r_1$, determined by $c$ modulo four. In general the lemma gives $u+v=\pm1$. In particular $w_{ij}=P+Q$ is impossible, since with no extra
layer this puts a unit vector, up to sign, on the line through two
distinct unit vectors $x_i,x_3$, so it is one of them. All nonzero
$w_{ij}$ are therefore the same, either $P$ or $Q$, since their
$P$-coordinates agree. At least one is nonzero.
Write $y$ for the common extra label. For $D\ge4$ we have the stronger
restriction
\begin{equation}\label{eq:fourprojection}
        [z_j]\in\{\pm[x_i],\pm[x_3]\}.
\end{equation}
For any fixed $x$ among $x_1,x_2,x_3$ at most one outside label line can
satisfy $[z]=\pm[x]$, since the affine line $x+\mathbb Q y$ meets the unit sphere
in at most two points and $x$ itself is excluded.

We record the elementary intersection used below. If a projected vector
lies, up to sign, on each affine line through $[x_i],[x_3]$ for
$i=1,2$, it is one of
\[
       \pm[x_3],\qquad \pm[(x_1-x_2)/3].
\]
Indeed, in coordinates $(X,Y)$ relative to $[x_1],[x_2]$, the lines
satisfy $X-2Y=\pm1$ and $Y-2X=\pm1$. Equal signs give the first
alternative and opposite signs the second. If both $[z_1],[z_2]$ are of the second
kind, projecting the vector identity modulo $y$ yields
\begin{equation}\label{eq:fourdiv}
        a_1-a_2=-\tfrac23(\pm B_1\pm B_2)\equiv0\pmod4.
\end{equation}
Indeed $y_P,y_Q,x_3$ lie in the same rational plane, and the coefficient
of $x_1-x_2$ gives the equality. The congruence uses
$\overline B_1=\overline B_2$.

\step{Different marks on $B_1,B_2$.}
Their difference must be $Q$ since the $P$-coordinates agree.
Each $i$ therefore sees a nonzero difference $Q$, and $y=y_P$.
Apply Lemma~\ref{lem:fourmix} to $B_1,B_2$ with $w=Q$ and select the
rounded set together with $i,P$, for either $i=1,2$.
The two $B$ counts cannot vanish, since this would leave only $x_i,y_P$.
The linear relation in the lemma and the original vector equation imply
\[
             r_n z_1-(D-n)z_2\in
             \mathbb Q x_i+\mathbb Q y_P
              \qquad (i=1,2).
\]
Thus $r_n[z_1]=(D-n)[z_2]$. The constant-ratio assertion gives
$[z_1]=\pm[z_2]$. The intersection calculation applies to this common
projection. The first alternative would give identical label lines.
The second requires $D=2$ by \eqref{eq:fourprojection}. In that case
\eqref{eq:fourdiv} shows that $W_1,W_2$ agree modulo four.
For a column $j$ with nonzero difference, both $i$ then use the same
$c$ modulo four, hence the same $r_1$, so the affine lines have equal
signs, a contradiction.

\step{Equal marks on $B_1,B_2$.}
Each row of $(w_{ij})$ is constant. If both rows are nonzero, the
intersection calculation applies to both projected labels.
For $D\ge4$ only $\pm[x_3]$ is possible, which cannot occur twice.
For $D=2$ the two signs for $i=1,2$ agree for both $j$ or disagree for
both $j$. Indeed $W_1-W_2\equiv(c_{1j}-c_{2j})B_j\pmod4$, where the
$c_{ij}$ are the odd multipliers above and both $B_j$ have residue $R$.
Agreement is impossible as before. Disagreement would give
\eqref{eq:fourdiv}, forcing agreement.

It remains that precisely one row, indexed by $i$, is nonzero. Its
difference is $Q$ and $y=y_P$. For $D\ge4$, distinctness in
\eqref{eq:fourprojection} forces the two projections to be, up to signs,
$[x_i]$ and $[x_3]$. The vector identity modulo $y_P$ then gives
$a_1-a_2=\pm B_j$ for one $j$, impossible modulo two.
For $D=2$ the mark difference between $W_1,W_2$ is $Q$.
Since $W_1-W_2=a_2-a_1$, the residue of $(a_2-a_1)/2$ is $Q$ or $Q+R$. Thus $g=(a_1+a_2)/2$ has residue $\overline a_3+Q$ or
$\overline a_3+Q+R$. Split the first two classes into two sets of divergence
$g$. In the first case select one copy and $P$. A witness would have
$a_1(X)=-a_2(X)$ and would give a relation between $x_1-x_2$ and
$y_P\notin U$, impossible. In the second case select one copy, $P$,
and either $B_j$. It follows that both $[z_j]$ lie in the rational line
spanned by $[x_1-x_2]$. Its intersection with the affine line through
$[x_i],[x_3]$ gives precisely $\pm[(x_1-x_2)/3]$ up to sign.
Now \eqref{eq:fourdiv} contradicts the mark difference $Q$.
This exhausts the cases and proves Theorem~\ref{thm:four}.
\qed

\section*{Declaration of AI use}
The author used OpenAI's ChatGPT to help develop mathematical arguments
and examples, run computational checks, and draft and revise the manuscript.
The author takes full responsibility for the content of this article.


\begin{thebibliography}{16}
\bibitem{Fu} Z. Fu, R. Luo, L. Tian and D. Ye.
Unit \(p\)-norm vector flows, integer flows and circular flows.
\arxiv{2612.47485v1} (2026).

\bibitem{H} H. Houdrouge, B. Miraftab and P. Morin.
2-dimensional unit vector flows. \arxiv{2602.21526} (2026).

\bibitem{Li} C. Li, J. Li, R. Luo and B. Su.
High-dimensional \(p\)-normed flows. \arxiv{2601.12036} (2026).

\bibitem{LT} L. M. Lov\'asz, C. Thomassen, Y. Wu and C.-Q. Zhang.
Nowhere-zero \(3\)-flows and modulo \(k\)-orientations.
\href{https://doi.org/10.1016/j.jctb.2013.06.003}{\emph{J. Combin. Theory Ser. B} \textbf{103} (2013), 587--598}.

\bibitem{LM} R. Luo, Y. Ma, D. C. Stephens and D. Ye.
Integer flows on cyclic covers of graphs. \arxiv{2610.29125} (2026).

\bibitem{LZZ} R. Luo, W. Zang and C.-Q. Zhang.
Nowhere-zero \(4\)-flows, simultaneous edge-colorings, and critical partial Latin squares.
\href{https://doi.org/10.1007/s00493-004-0039-2}{\emph{Combinatorica} \textbf{24} (2004), 641--657}.

\bibitem{Makeev} V. V. Makeev.
Equilateral simplices in normed \(4\)-space.
\href{https://doi.org/10.1007/s10958-007-0436-3}{\emph{J. Math. Sci. (N.Y.)} \textbf{140} (2007), 548--550}.

\bibitem{complex} D. Mattiolo, G. Mazzuoccolo, J. Rajn\'ik and G. Tabarelli.
A lower bound for the complex flow number of a graph: A geometric approach.
\href{https://doi.org/10.1002/jgt.23075}{\emph{J. Graph Theory} \textbf{106} (2024), 239--256}.

\bibitem{MMRT} D. Mattiolo, G. Mazzuoccolo, J. Rajn\'ik and G. Tabarelli.
Geometric description of \(d\)-dimensional flows of a graph.
\href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{\emph{Australas. J. Combin.} \textbf{94} (2026), 376--384}.

\bibitem{MU} B. Miraftab and N. Ulyanov.
Vector flows with arbitrary norms. \arxiv{2612.50831v1} (2026).

\bibitem{NW} C. St. J. A. Nash-Williams.
Edge-disjoint spanning trees of finite graphs.
\href{https://doi.org/10.1112/jlms/s1-36.1.445}{\emph{J. London Math. Soc.} \textbf{36} (1961), 445--450}.

\bibitem{Petty} C. M. Petty.
Equilateral sets in Minkowski spaces.
\href{https://doi.org/10.1090/S0002-9939-1971-0275294-8}{\emph{Proc. Amer. Math. Soc.} \textbf{29} (1971), 369--374}.

\bibitem{Th} C. Thomassen.
Group flow, complex flow, unit vector flow, and the \((2+\epsilon)\)-flow conjecture.
\href{https://doi.org/10.1016/j.jctb.2014.02.012}{\emph{J. Combin. Theory Ser. B} \textbf{108} (2014), 81--91}.

\bibitem{Tutte} W. T. Tutte.
A contribution to the theory of chromatic polynomials.
\href{https://doi.org/10.4153/CJM-1954-010-9}{\emph{Canad. J. Math.} \textbf{6} (1954), 80--91}.

\bibitem{Uly} N. Ulyanov.
Graph Puzzles I.1: Oriented Berge--Fulkerson conjecture.
\arxiv{2501.05348v3} (2026).

\bibitem{W} Y. Wang, J. Cheng, R. Luo and C.-Q. Zhang.
Vector flows and integer flows.
\href{https://doi.org/10.1137/151006329}{\emph{SIAM J. Discrete Math.} \textbf{29} (2015), 2166--2178}.
\end{thebibliography}
\end{document}